\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Transition Score Leakage in Finite-State Binary Testing},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\A}{\mathcal A}
\newcommand{\Y}{\mathcal Y}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathcal F}
\newcommand{\OL}{\mathrm{OL}}
\newcommand{\const}{\mathrm{const}}
\newcommand{\homog}{\mathrm{hom}}
\newcommand{\clk}{\mathrm{clk}}
\title{Transition Score Leakage in Finite-State Binary Testing}
\author{Lin Tao\\[3pt]
\small Independent Researcher, Shanghai, China\\
\small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{16 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We study finite-state experiment selection in binary testing of fixed finite
full-support channels. The detector observes the actual action-output record.
For homogeneous controllers restricted to actions of maximum positive relative
entropy, we give two gain ceilings on any fixed compact interior interval
of type-I levels. One is of order $1+\sqrt{B_n}$ in the transition score
leakage $B_n$. The other is of order $K$ in the number of states, with no
leakage or absorption restriction. Both allow arbitrary cycles. For
diverging $K=o(\sqrt n)$ and distinct maximizing variance extremes, a
homogeneous construction attains linear gain on a fixed small window of
radius of order $K/\sqrt n$ about the median. Under the same variance
contrast, the acyclic class has sharp order $K^{1/3}$ on its narrower
near-median window. We also give matching linear gains within a prescribed
absorption moment budget. A free deterministic clock extends the linear
lower bound to any fixed multiple of the $K/\sqrt n$ window. The comparisons
use the exact best fixed action and the exact public randomized open-loop
benchmark at the same horizon and type-I level.
\end{abstract}

\section{Model and results}\label{sec:model}

A bound in terms of what one state transition reveals about the score need
not be a bound in terms of how many states the controller has. A controller
can keep the state set small but repeatedly disclose the current score.
We give both a leakage ceiling and a state-count ceiling for homogeneous
controllers on compact interior intervals of type-I levels. They depend on
different resources. The detector's memory is unrestricted in both comparisons.

The state-count argument uses the actual occupation probabilities of the
states to lower-bound the score variance left after a fixed-length block
endpoint is observed. This yields a Fourier contraction up to frequencies
of order $1/K$ and a normal-mixture comparison at the exact horizon.
It gives a matching upper bound for the homogeneous construction below
without imposing acyclicity or fast absorption. That upper bound is
matched on the stated small near-median window; the acyclic, fast-absorbing
and clocked classes have their own resource and level assumptions.

\subsection{A fixed experiment and an unrestricted detector}
Let $\A$ and $\Y$ be finite. A fresh observation from action $a\in\A$
has law $P_a$ under $P$ and $Q_a$ under $Q$. Assume
\begin{equation}\label{eq:support}
 P_a(y)>0,\qquad Q_a(y)>0 \qquad(a\in\A,\ y\in\Y).
\end{equation}
All logarithms are natural. Write
\begin{equation}\label{eq:scores}
 \begin{gathered}
 Z_a(y)=\log\frac{P_a(y)}{Q_a(y)},\qquad
 D_a=\E_{P_a}Z_a,\qquad v_a=\Var_{P_a}(Z_a),\\
 D_*=\max_{a\in\A}D_a>0,\qquad \M=\{a:D_a=D_*\},\\
 X_a(y)=Z_a(y)-D_* \quad(a\in\M),\qquad
 v_-=\min_{a\in\M}v_a,\quad v_+=\max_{a\in\M}v_a,\qquad
 B_\star=\max_{a\in\M,y\in\Y}|X_a(y)|.
 \end{gathered}
\end{equation}
We have $0<v_-\le v_+\le B_\star^2$. A zero-variance maximizing
action would have constant likelihood ratio by full support.
Normalization would force $P_a=Q_a$, contrary to $D_*>0$.
Choose fixed $a_-,a_+\in\M$ attaining the two variance extremes.

A controller has a finite state set $\mathcal S$ and a common initial
law $\nu$. At trial $t$, it selects $A_t$ by $\pi_t(\cdot\mid J_{t-1})$,
observes $Y_t$ from the chosen experiment, and draws $J_t$ by
$U_t(\cdot\mid J_{t-1},A_t,Y_t)$. The action and update kernels are
the same under $P$ and $Q$ and use fresh private randomness at each
draw. Every persistent variable influencing a later draw belongs to
the state. Homogeneous controllers use $\pi,U$ independent of $t$.
Clocked controllers have access to the deterministic index $t$ without
charging it to the state count. The design may depend on the prescribed
$n$ and $\alpha$.

The detector sees the actual record
$\mathcal R_n=(A_1,Y_1,\ldots,A_n,Y_n)$ and has unrestricted
memory. The controller can access its current state and the inputs
specified by its kernels. A test $T(\mathcal R_n)\in[0,1]$ accepts $P$
with that probability, so
\begin{equation}\label{eq:errors}
 \alpha(T)=\E_P(1-T),\qquad \beta(T)=\E_QT.
\end{equation}
For a fixed controller $\mathsf C$, write $\beta_{\mathsf C}^*(n,\alpha)$
for the optimal type-II error subject to $\alpha(T)\le\alpha$.

An open-loop schedule selects the entire action vector independently
of the observations using a seed of common law. The seed may be public,
and the type-I constraint is global over its distribution.
Write $\beta_{\OL}^*(n,\alpha)$ for the optimum over arbitrary such
schedules and tests, and $\beta_{\const}^*(n,\alpha)$ for the optimum
over single actions repeated $n$ times. Both benchmarks may use any
action in $\A$. In particular
\begin{equation}\label{eq:classes}
 \beta_{\OL}^*(n,\alpha)\le\beta_{\const}^*(n,\alpha).
\end{equation}
All gains use the same horizon and type-I level on both sides.

\subsection{Transition score leakage}
For a homogeneous controller supported on $\M$, let $X_t=X_{A_t}(Y_t)$.
For a state edge $i\to j$ let
\begin{equation}\label{eq:edges}
 \begin{aligned}
 p_{ij}&=\sum_{a\in\M,\,y\in\Y}\pi(a\mid i)P_a(y)U(j\mid i,a,y),\\
 r_{ij}(a,y)&=\frac{\pi(a\mid i)P_a(y)U(j\mid i,a,y)}{p_{ij}}
                   \quad(p_{ij}>0),\\
 \mu_{ij}&=\E_{r_{ij}} X_a(y),\qquad v_{ij}=\Var_{r_{ij}}(X_a(y)).
 \end{aligned}
\end{equation}
Moments on edges of probability zero are set to zero. The budget
\begin{equation}\label{eq:leakage}
 B_n(\mathsf C)=\sum_{t=1}^n \E_P\mu_{J_{t-1},J_t}^2
\end{equation}
measures the variation in the conditional mean of the centered score
given one actual state transition. It depends on the implementation.
For example, a one-state implementation of a fixed action has $B_n=0$.
Adding an unused register $J_t=Y_t$ gives $B_n=nv_a$ for the same
observed experiment. The budget uses a second moment of conditional means
on the score scale.

For $\alpha\in(0,1)$ put $q_\alpha=\Phi^{-1}(\alpha)$, where $\Phi$
and $\varphi$ denote the standard normal CDF and density. Use the choices
\begin{equation}\label{eq:branches}
 (b,o,s)=
 \begin{cases}
 (a_-,a_+,-1),&\alpha<1/2,\\
 (a_+,a_-,+1),&\alpha\ge 1/2.
 \end{cases}
\end{equation}
The Gaussian reference level is
\begin{equation}\label{eq:t0}
 \delta=\sqrt{n v_b}\,q_\alpha,\qquad t_0=nD_*+\delta .
\end{equation}
The notation $b_n,\delta_n,t_{0,n}$ specializes these quantities to
$\alpha_n$. The reference serves as a common point for the finite
error bounds. Exact optima use the randomized cutoff in
\eqref{eq:NP}.

\begin{theorem}[Full-record ceiling for arbitrary cycles]\label{thm:leakage}
Fix a compact interval $I\subset(0,1)$. For the fixed family
\eqref{eq:support}--\eqref{eq:scores}, there exist constants
$c_I,C_I,H_I>0$, depending only on the family and $I$, such that
for every $n\ge1$ and $\alpha\in I$, every homogeneous controller
whose actions all belong to $\M$ satisfies
\begin{align}
 \beta_{\mathsf C}^*(n,\alpha)
 &\ge c_I n^{-1/2}\exp\{-t_0-H_I(1+\sqrt{B_n(\mathsf C)})\},
 \label{eq:leak-controller}\\
 c_I n^{-1/2}e^{-t_0}\le\beta_{\const}^*(n,\alpha)
 &\le C_I n^{-1/2}e^{-t_0}.\label{eq:leak-fixed}
\end{align}
The state count, cycle structure, and residence times are unrestricted.
In particular, the signed gain obeys
\begin{equation}\label{eq:leak-gain}
 \log\frac{\beta_{\OL}^*}{\beta_{\mathsf C}^*}
 \le \log\frac{\beta_{\const}^*}{\beta_{\mathsf C}^*}
 \le C(1+\sqrt{B_n(\mathsf C)}),
\end{equation}
where $C$ depends only on the family and $I$.
\end{theorem}

The gain of an individual controller is one-sided in \eqref{eq:leak-gain}.
A supremum of gains is nonnegative whenever the feasible class includes
the policies of the relevant benchmark, even if its optimum is only
approached. Inclusion is a separate condition from the ceiling.

\begin{corollary}[Raw leakage of acyclic state graphs]\label{cor:dag}
Under Theorem~\ref{thm:leakage}, suppose the positive-probability state
graph on at most $K$ states becomes acyclic after deletion of self-loops.
Then $B_n\le 2B_\star^2(K-1)$ and the gain against either exact
benchmark is at most $C(1+\sqrt K)$ on compact interior level intervals.
The statement permits arbitrarily slow exits and requires no
absorption-time moment. This general-purpose bound is sharpened on
the near-median window below by Theorem~\ref{thm:dag-upper}, not by
reducing the raw leakage estimate.
\end{corollary}

\subsection{A state-count ceiling for arbitrary cycles}
For a homogeneous controller as in Theorem~\ref{thm:leakage} with at most
$K$ states, let $R=(p_{ij})$ be its state transition matrix under $P$.
Use $P_i,\E_i$ for the probability and expectation with start at state $i$.
Put
\begin{align*}
 W_m&=\sum_{k=1}^m X_k, &
 v_i^{\rm row}&=\sum_{a\in\M}\pi(a\mid i)v_a,\\
 V_n^{\rm row}&=\sum_{k=1}^n v_{J_{k-1}}^{\rm row}, &
 A(t)_{ij}&=\E_i[e^{itX_1}\ind_{\{J_1=j\}}].
\end{align*}
The matrix norm below is the maximum absolute row sum.
\begin{theorem}[Homogeneous state-count ceiling]\label{thm:hom-width}
Under \eqref{eq:support}--\eqref{eq:scores}, uniformly over these
controllers, there are $C,c,\epsilon_0>0$ depending only on the experiment such that
\begin{align}
 \|A(t)^k\|_\infty &\le C e^{-c k t^2}
       && (k\ge0,\ |t|\le \epsilon_0/K),\label{width:damping}\\
 \sup_x\left|P(W_n\le x)-\E_P\Phi(x/\sqrt{V_n^{\rm row}})\right|
       &\le C K/\sqrt n .\label{width:cdf}
\end{align}
For every compact interval $I\subset(0,1)$ there are
$c_I,H_I,C_I'>0$, depending only on the experiment and $I$, such that
for all $n,K\ge1$ and $\alpha\in I$,
\begin{equation}\label{width:interior-error}
 \beta_{\mathsf C}^*(n,\alpha)\ge
 c_I n^{-1/2}\exp(-t_0-H_I K).
\end{equation}
The signed gain against either exact comparator at the same horizon and
level is at most $C_I' K$. The upper bound does not require distinct
maximizing variances, an absorption assumption or a bound on $B_n(\mathsf C)$.
\end{theorem}
The mixture in \eqref{width:cdf} is a reference law, not the conditional law
of $W_n$ given the variance sum. The proof is in
Section~\ref{width:sec}. Theorem~\ref{thm:leakage} gives a separate bound in
terms of the actual leakage rather than the state cap.

\subsection{State-count bounds with separate resources}
For the lower constructions, assume in addition that $v_-<v_+$ and
let the integer budgets satisfy
\begin{equation}\label{eq:budget}
 K_n\to\infty,\qquad K_n=o(\sqrt n).
\end{equation}
\begin{theorem}[A homogeneous controller without a clock]\label{thm:hom}
Under \eqref{eq:support}--\eqref{eq:scores} with $v_-<v_+$, there are constants
$a_0,c_0,C_{\homog},\theta_{\homog}>0$, depending only on the fixed experiment,
with the following property. For every sequence \eqref{eq:budget} and
every level sequence satisfying
\begin{equation}\label{eq:narrow}
 |\alpha_n-1/2|\le a_0K_n/\sqrt n,
\end{equation}
there is a homogeneous randomized controller $\mathsf C_{\homog,n}$ with
initial state zero and at most $K_n$ states, using only $a_-,a_+$, for
which, for all sufficiently large $n$,
\begin{align}
 \beta_{\mathsf C_{\homog,n}}^*(n,\alpha_n)
   &\le C_{\homog}n^{-1/2}\exp(-t_{0,n}-\theta_{\homog}K_n),
       \label{eq:hom-upper}\\
 \beta_{\const}^*(n,\alpha_n)
   &\ge\beta_{\OL}^*(n,\alpha_n)
    \ge c_0 n^{-1/2}\exp(-t_{0,n}).\label{eq:common-lower}
\end{align}
The current state determines the action. The update uses the state, the observation and fresh randomness.
\end{theorem}

The last construction and Theorem~\ref{thm:hom-width} give the sharp
order when cycles are allowed. For $B\in\{\OL,\const\}$ let
$\mathcal G^{\homog}_{B,n}$ be the supremum of
$\log(\beta_B^*(n,\alpha_n)/\beta_{\mathsf C}^*(n,\alpha_n))$ over the
whole homogeneous class on at most $K_n$ states, with actions in $\M$.
Under \eqref{eq:budget} and \eqref{eq:narrow}, with $v_-<v_+$, for all sufficiently large $n$,
\begin{equation}\label{eq:hom-width-match}
 \theta_{\homog}K_n-\log(C_{\homog}/c_0)
 \le \mathcal G^{\homog}_{\OL,n}
 \le \mathcal G^{\homog}_{\const,n}
 \le C K_n .
\end{equation}
The lower bound uses \eqref{eq:hom-upper} and \eqref{eq:common-lower}
at the identical horizon and level. It is restricted to
\eqref{eq:narrow}; no matching lower estimate is asserted away from this
window.

\begin{theorem}[Acyclic homogeneous achievability]\label{thm:dag-lower}
Under the same assumptions, there exist constants
$a_{\rm d},\theta_{\rm d},C_{\rm d}>0$ depending only on the experiment
such that, for every sequence \eqref{eq:budget} and
\begin{equation}\label{eq:dag-window}
 |\alpha_n-1/2|\le a_{\rm d}K_n^{1/3}/\sqrt n,
\end{equation}
there is a homogeneous controller $\mathsf C_{\rm d,n}$ on at most
$K_n$ states, using only $a_-,a_+$ and no free clock, whose graph is
acyclic after deletion of self-loops. Eventually
\begin{equation}\label{eq:dag-lower-beta}
 \beta_{\mathsf C_{\rm d,n}}^*(n,\alpha_n)
 \le C_{\rm d}n^{-1/2}\exp(-t_{0,n}-\theta_{\rm d}K_n^{1/3}).
\end{equation}
The same-level comparator bound \eqref{eq:common-lower} holds. In
particular, the gain against either exact comparator is
$\Omega(K_n^{1/3})$.
\end{theorem}

\begin{theorem}[Improved near-median ceiling for acyclic controllers]
\label{thm:dag-upper}
Under the assumptions and window \eqref{eq:budget} and
\eqref{eq:dag-window} of Theorem~\ref{thm:dag-lower}, let
$\mathsf C$ be any homogeneous controller supported on $\M$ whose
positive-probability graph on at most $K_n$ states becomes acyclic
upon deletion of self-loops. All persistent states, including any
layer positions and terminal labels, count towards $K_n$. There is no
free clock, exit-probability bound, or absorption moment assumption.
Put $r_K=1+K_n^{1/3}$. There are constants $H,c,C>0$, depending only on
the fixed experiment and the fixed window constant, such that eventually,
uniformly over these controllers,
\begin{align}
 \beta_{\mathsf C}^*(n,\alpha_n)
 &\ge r_K n^{-1/2}\exp(-t_{0,n}-Hr_K),\label{eq:dag-upper-beta}\\
 c n^{-1/2}e^{-t_{0,n}}
 &\le\beta_{\OL}^*(n,\alpha_n)\le\beta_{\const}^*(n,\alpha_n)
 \le C n^{-1/2}e^{-t_{0,n}}.\label{eq:dag-comparator}
\end{align}
In particular the signed gain against either exact benchmark is at
most $C'(1+K_n^{1/3})$.
\end{theorem}

For $B\in\{\OL,\const\}$ write $\mathcal G^{\rm DAG}_{B,n}$ for the
supremum of $\log(\beta_B^*/\beta_{\mathsf C}^*)$ over this same
homogeneous acyclic class. Theorems~\ref{thm:dag-lower} and
\ref{thm:dag-upper} yield, on precisely \eqref{eq:dag-window},
\begin{equation}\label{eq:dag-gap}
 c_1K_n^{1/3}-C_1
 \le\mathcal G^{\rm DAG}_{\OL,n}
 \le\mathcal G^{\rm DAG}_{\const,n}
 \le C_2(1+K_n^{1/3}).
\end{equation}
Thus both suprema have order $\Theta(K_n^{1/3})$ for the fixed
experiment with $0<v_-<v_+$ and on the stated small window. This
matches the growth order, not a leading constant or the gain of each
controller. The general compact-level result of Corollary~\ref{cor:dag}
is unchanged outside the stated window.

\begin{theorem}[A controller supplied with a deterministic clock]\label{thm:clk}
Under \eqref{eq:support}--\eqref{eq:scores} with $v_-<v_+$, for each fixed finite $A_0\ge0$ there are
constants $C_{\clk},\theta_{\clk}>0$ such that, whenever
\eqref{eq:budget} holds and
\begin{equation}\label{eq:wide}
 |\alpha_n-1/2|\le A_0K_n/\sqrt n,
\end{equation}
there is a randomized controller $\mathsf C_{\clk,n}$ with initial state
zero, at most $K_n$ states, and a free deterministic clock, using only
$a_-,a_+$, such that eventually
\begin{equation}\label{eq:clk-upper}
 \beta_{\mathsf C_{\clk,n}}^*(n,\alpha_n)
 \le C_{\clk}n^{-1/2}\exp(-t_{0,n}-\theta_{\clk}K_n).
\end{equation}
The lower bound \eqref{eq:common-lower} holds at these same levels.
The positive controller constants may depend on $A_0$.
\end{theorem}

\begin{corollary}[Exact open-loop and fixed-action gains]\label{cor:gain}
For either construction in its stated regime, with $j\in\{\homog,\clk\}$,
\begin{equation}\label{eq:gain}
 -\log\beta_{\mathsf C_{j,n}}^*(n,\alpha_n)
  +\log\beta_{\OL}^*(n,\alpha_n)
 \ge\theta_jK_n-\log(C_j/c_0)=\Omega(K_n).
\end{equation}
The same inequality holds with $\beta_{\const}^*$ in place of
$\beta_{\OL}^*$. The comparison includes every observation-independent public seed.
\end{corollary}

Fix $C_\tau>0$. The fast-absorbing class $\mathfrak F_n(K,C_\tau)$
consists of homogeneous controllers with a fixed initial state and at
most $K$ states in total, counting transient states and absorbing labels.
Every action belongs to $\M$, and each label uses a fixed action on
all trials after entry. Continue the actual kernels beyond horizon $n$
and define $\tau$ as the first time in an absorbing label, with $\tau=0$
if the initial state is absorbing. The budget on the untruncated time under $P$ is
\begin{equation}\label{eq:fast-class}
 \E_P\tau^{3/2}\le C_\tau K^3.
\end{equation}
For $B\in\{\OL,\const\}$ let
\begin{equation}\label{eq:class-gain}
 \mathcal G^{\rm fast}_{B,n}
 =\sup_{\mathsf C\in\mathfrak F_n(K_n,C_\tau)}
    \log\frac{\beta_B^*(n,\alpha_n)}{\beta_{\mathsf C}^*(n,\alpha_n)}.
\end{equation}
An initially absorbing controller belongs to the class. The infimum
of $\beta_{\mathsf C}^*$ over this class is positive for fixed $n,\alpha<1$,
since every feasible test has $\beta\ge(1-\alpha)e^{-n\max_{a,y}Z_a(y)}$.

\begin{theorem}[Fast absorption]\label{thm:fast-upper}
Under the hypotheses of Theorem~\ref{thm:leakage}, fast-absorbing controllers obey the
compact-level gain ceiling $C_{I,C_\tau}(1+K)$ against either benchmark.
With \eqref{eq:budget} and levels in \eqref{eq:wide}, uniformly in the
same class, there are constants $H,C_{\rm fix}>0$ such that eventually
\begin{align}
 \beta_{\mathsf C}^*(n,\alpha_n)
 &\ge K_n n^{-1/2}\exp(-t_{0,n}-HK_n),\label{eq:fast-main-lower}\\
 \beta_{\OL}^*(n,\alpha_n)\le\beta_{\const}^*(n,\alpha_n)
 &\le C_{\rm fix}n^{-1/2}\exp(-t_{0,n}).\label{eq:fixed-main-upper}
\end{align}
The signed gain against either comparator is consequently at most
$HK_n+\log C_{\rm fix}-\log K_n$ in this regime.
\end{theorem}
\begin{corollary}[Matching order with the same moment constant]
\label{cor:matching}
Assume $v_-<v_+$. For every fixed $C_\tau>0$, there are $a_{C_\tau},c,H>0$ such that for
every sequence \eqref{eq:budget} and
$|\alpha_n-1/2|\le a_{C_\tau}K_n/\sqrt n$, eventually
\begin{equation}\label{eq:matching-main}
 cK_n-O(1)
 \le\mathcal G_{\OL,n}^{\rm fast}
 \le\mathcal G_{\const,n}^{\rm fast}
 \le HK_n+O(1).
\end{equation}
Thus the optimal gain within $\mathfrak F_n(K_n,C_\tau)$ has order
$\Theta(K_n)$ on this fixed small window, for either exact comparator.
The lower construction and the ceiling use the identical $K_n$ and
the identical prescribed constant $C_\tau$.
\end{corollary}

\section{Exact likelihood and tests}\label{sec:testing}

\subsection{Marginalization over the controller}
For any state--action--output path, its probability under $P$ is
\begin{equation}\label{eq:path}
 \nu(j_0)\prod_{t=1}^n
       \pi_t(a_t\mid j_{t-1})P_{a_t}(y_t)U_t(j_t\mid j_{t-1},a_t,y_t).
\end{equation}
Under $Q$, replace each $P_{a_t}$ by $Q_{a_t}$. For a fixed record $r$,
the observation factors pull out of the sum over the state paths.
The remaining factor is the common sum of $\nu(j_0)$ times the products
of the action and update kernels. Thus on common record support,
\begin{equation}\label{eq:LLR}
 L_n=\log\frac{dP_{\mathcal R_n}}{dQ_{\mathcal R_n}}
     =\sum_{t=1}^n Z_{A_t}(Y_t),\qquad
 \E_QT=\E_P(e^{-L_n}T).
\end{equation}
The state transition probabilities themselves can differ under $P$ and
$Q$. If the physical states and independent controller coins are recorded
too, their augmented likelihood has the same expression. Averaging any
augmented-record test under $P$ conditional on $\mathcal R_n$ then
preserves both errors. For an open-loop seed of common law, conditioning
leaves the deterministic action vector, so the joint likelihood with the
public seed also has expression \eqref{eq:LLR}.

Because $L_n$ has finitely many values, an exact level-$\alpha$ test can be
written as
\begin{equation}\label{eq:NP}
 T^*=\ind_{\{L_n>\lambda\}}+\rho\ind_{\{L_n=\lambda\}},\qquad
 F(\lambda-)\le\alpha\le F(\lambda),\qquad
 \rho=\frac{F(\lambda)-\alpha}{P(L_n=\lambda)},
\end{equation}
where $F(x)=P(L_n\le x)$ and $\lambda$ is a support quantile.
For any test with at least as much $P$-acceptance as $T^*$, the signs of
$e^{-L_n}-e^{-\lambda}$ and $T-T^*$ show
\[
 \E_P[e^{-L_n}(T-T^*)]
 \ge e^{-\lambda}\E_P(T-T^*)\ge0.
\]
This proves the exact Neyman--Pearson characterization, including
randomized ties, in the orientation \eqref{eq:errors}.

Every feasible test, with arbitrary tie randomization, satisfies
\begin{equation}\label{eq:mass}
 \beta(T)\ge e^{-h}\E_P[T\ind_{\{L_n\le h\}}]
         \ge e^{-h}\big(P(L_n\le h)-\alpha\big).
\end{equation}
This follows by restricting \eqref{eq:LLR} to $L_n\le h$ and deducting at
most $\E_P(1-T)\le\alpha$ from the mass on that event.

\subsection{Normal approximation and interval probabilities}
For independent summands with possibly different laws, the
Berry--Esseen inequality gives
\begin{equation}\label{eq:BE}
 \sup_x\left|P\left(\sum_iX_i\le x\right)
       -\Phi\left(\frac{x-\sum_i\E X_i}{\sqrt V}\right)\right|
 \le C_{\rm BE}\frac{\sum_i\E|X_i-\E X_i|^3}{V^{3/2}},
 \quad V=\sum_i\Var(X_i)>0.
\end{equation}
For this standard form see, for example, Chen, Goldstein, and
Shao~\cite[Theorem 3.6]{CGS}. In the applications to interval bounds the summands are
bounded uniformly and $V\ge c n$, so the error is at most $B/\sqrt n$.
The same estimate holds for the strict CDF by taking a left limit against
the continuous normal CDF. It follows that
\begin{equation}\label{eq:interval}
 \sup_xP\left(\sum_iX_i\in[x,x+\ell]\right)
 \le C(\ell+1)/\sqrt n\qquad(\ell\ge0).
\end{equation}
Subtract the strict CDF at $x$ from the weak CDF at $x+\ell$. The normal increment is at most $\ell/\sqrt{2\pi c n}$, and the two
approximation errors contribute $2B/\sqrt n$. In particular this
also bounds single atoms. Conditional versions with uniform constants can
be averaged without multiplying the error by the number of conditioning
events.

\begin{lemma}[From a CDF margin to an exact error bound]\label{lem:transfer}
Suppose a controller satisfies, for fixed $d,C>0$,
\begin{equation}\label{eq:margin}
 P(L_n<t_{0,n})\le\alpha_n-dK_n/\sqrt n,\qquad
 \sup_xP(L_n\in[x,x+\ell])\le C(\ell+1)/\sqrt n.
\end{equation}
Then there are fixed $\theta,C'>0$ such that eventually
\[
 \beta_{\mathsf C}^*(n,\alpha_n)
 \le C'n^{-1/2}\exp(-t_{0,n}-\theta K_n).
\]
\end{lemma}
\begin{proof}
Choose $0<\theta<d/(2C)$ and put $t=t_{0,n}+\theta K_n$.
The strict rejection probability of $T=\ind_{\{L_n\ge t\}}$ is at most
\[
 \alpha_n-dK_n/\sqrt n+C(\theta K_n+1)/\sqrt n\le\alpha_n
\]
eventually, since $K_n\to\infty$. This test accepts every threshold tie.
An exact-level NP test can only improve its type-II error. The disjoint
half-open shells $[t+j,t+j+1)$, $j=0,1,\ldots$, give
\begin{align*}
 \E_QT
 &=\E_P[e^{-L_n}\ind_{\{L_n\ge t\}}]\\
 &\le e^{-t}\sum_{j\ge0}e^{-j}P(t+j\le L_n<t+j+1)
 \le \frac{2C}{1-e^{-1}}n^{-1/2}e^{-t}.
\end{align*}
Thus no atom is omitted and the $n^{-1/2}$ factor is retained.
\end{proof}

\begin{remark}[Reference threshold versus exact cutoff]\label{rem:quantile}
For the all-baseline experiment, \eqref{eq:BE} and a positive normal
density near zero imply that one fixed $M_1<\infty$ gives
\[
 P_b(L_n\le t_{0,n}-M_1)<\alpha_n
       <P_b(L_n\le t_{0,n}+M_1)
\]
eventually whenever $q_n\to0$. Therefore an exact baseline NP cutoff
$\lambda_{b,n}$ satisfies $\lambda_{b,n}=t_{0,n}+O(1)$, uniformly in
the two baseline choices. The centered reference $\delta_n$ is negative
below the median and nonnegative above it. The centered exact cutoff
$\lambda_{b,n}-nD_*$ need not have that sign when the level is within
$O(n^{-1/2})$ of the median. Its distance from the conditional means controls the comparisons that follow.
\end{remark}

\section{Proof of the leakage ceiling}\label{sec:leakproof}

\subsection{Conditional laws on actual state paths}
For a positive-probability path $\mathbf J=(J_0,\ldots,J_n)=\mathbf j$
under $P$, divide \eqref{eq:path} by
$\nu(j_0)\prod_t p_{j_{t-1},j_t}$. The conditional law of the actual
$((A_t,Y_t))_{t=1}^n$ is
\begin{equation}\label{eq:state-product}
 \prod_{t=1}^n r_{j_{t-1},j_t}(a_t,y_t).
\end{equation}
Hence the score increments given the full state path are independent
with means $\mu_{j_{t-1},j_t}$ and variances $v_{j_{t-1},j_t}$.
The path is used only to analyze the likelihood distribution
in \eqref{eq:LLR}. All testing constraints refer to the original experiment.

Define $v_i=\sum_{a\in\M}\pi(a\mid i)v_a$ and
$\ell_i=\sum_jp_{ij}\mu_{ij}^2$. Centering and total variance give
\begin{equation}\label{eq:edge-centering}
 \sum_jp_{ij}\mu_{ij}=0,\qquad
 \sum_j p_{ij}v_{ij}=v_i-\ell_i,\qquad v_i\in[v_-,v_+].
\end{equation}
In the actual state filtration $\sigma(J_0,\ldots,J_t)$, the sum
$M_t=\sum_{k=1}^t \mu_{J_{k-1},J_k}$ is a martingale with increments
bounded by $B_\star$. Its final value is $\E_P[L_n-nD_*\mid\mathbf J]$.
Orthogonality gives the exact budget identity
\begin{equation}\label{eq:mean-mart}
 \E_P M_n^2=B_n,\qquad
 \E_P|M_n|\le\sqrt{B_n},\qquad B_n\le B_\star^2n .
\end{equation}

Write $V_n=\sum_t v_{J_{t-1},J_t}$ for the conditional score variance,
$V_n^0=\sum_t v_{J_{t-1}}$ for its reference, and
$A_n^{\rm leak}=\sum_t \ell_{J_{t-1}}$ for the cumulative predictable
leakage. Equation~\eqref{eq:edge-centering} makes the following residual
a martingale:
\[
 N_t=\sum_{k=1}^t
   \left[v_{J_{k-1},J_k}-(v_{J_{k-1}}-\ell_{J_{k-1}})\right]
\]
Both the subtracted conditional mean and the edge variance belong to $[0,B_\star^2]$, so
$\E_PN_n^2\le nB_\star^4$. In particular,
\begin{equation}\label{eq:variance-split}
 \begin{gathered}
 V_n=V_n^0+N_n-A_n^{\rm leak},\qquad
 V_n^0\in[nv_-,nv_+],\qquad \E_PA_n^{\rm leak}=B_n,\\
 A_n^{\rm leak}\ge0,\qquad
 \E_P|V_n-V_n^0|\le B_\star^2\sqrt n+B_n .
 \end{gathered}
\end{equation}
The decomposition keeps $A_n^{\rm leak}$ random. It also yields
$\E_P(L_n-nD_*)^2=\E_P V_n+\E_PM_n^2=\E_PV_n^0\le nv_+$.

\subsection{A centered normal mixture}
Define $\mathcal E=\{V_n\ge nv_-/2\}$ and the deterministic CDF
$\mathcal H_n(x)=\E_P\Phi(x/\sqrt{V_n^0})$. Markov's inequality
and \eqref{eq:variance-split} give
\begin{equation}\label{eq:bad-paths}
 P(\mathcal E^c)\le \frac{2\E_P|V_n-V_n^0|}{nv_-}
                \le C(n^{-1/2}+B_n/n).
\end{equation}
On every path in $\mathcal E$, apply \eqref{eq:BE} to
\eqref{eq:state-product}. The sum of the conditional third absolute
central moments is at most $2B_\star V_n$, so the error is at most
$C/\sqrt n$. Some edge variances may vanish. On such a path the
conditional Gaussian CDF is $\Phi((x-M_n)/\sqrt{V_n})$.
Removing the mean costs at most $C|M_n|/\sqrt n$ uniformly in $x$.
Also, for $v>0$,
\begin{equation}\label{eq:variance-derivative}
 \frac{\partial}{\partial v}\Phi(x/\sqrt v)
   =-\frac{x}{2v^{3/2}}\varphi(x/\sqrt v),\qquad
 \sup_x\left|\frac{\partial}{\partial v}\Phi(x/\sqrt v)\right|
   \le \frac{\sup_z|z\varphi(z)|}{2v}.
\end{equation}
Both variances are at least $nv_-/2$ on $\mathcal E$. Replacing $V_n$
by $V_n^0$ therefore costs at most $C|V_n-V_n^0|/n$ on that event.
Average over the actual path law and bound the CDF difference on
$\mathcal E^c$ by $1$. Using \eqref{eq:mean-mart},
\eqref{eq:variance-split} and \eqref{eq:bad-paths} gives
\begin{align}
 \sup_x\big|P(L_n\le nD_*+x)-\mathcal H_n(x)\big|
 &\le C\left(n^{-1/2}+\sqrt{B_n/n}+B_n/n\right)\notag\\
 &\le C_0(1+\sqrt{B_n})/\sqrt n.\label{eq:mixture}
\end{align}
The last step uses $B_n\le B_\star^2n$. The estimate holds for the
strict CDF by continuity of $\mathcal H_n$. No independence of the
path mean, variance, and predictable leakage is required.

\subsection{Two threshold regimes and the prefactors}
Write $\alpha_+=\max I$ and $Q_I=\max_{\alpha\in I}|q_\alpha|$.
Pointwise in $V_n^0\in[nv_-,nv_+]$, the sign choice in
\eqref{eq:branches} gives $\Phi(\delta/\sqrt{V_n^0})\ge\alpha$.
For $0\le h\le \sqrt n$,
\begin{equation}\label{eq:mixture-slope}
 \mathcal H_n(\delta+h)-\mathcal H_n(\delta)\ge d_I h/\sqrt n,\qquad
 d_I=\frac{1}{\sqrt{v_+}}\min_{|z|\le (Q_I\sqrt{v_+}+1)/\sqrt{v_-}}
                   \varphi(z)>0 .
\end{equation}
This follows by integrating the normal density over the stated
standardized range on each path. Put $r_n=1+\sqrt{B_n}$ and choose
$A\ge\max\{1,(C_0+1)/d_I,2/(1-\alpha_+)\}$. If
$r_n/\sqrt n\le 1/A$, then $h=Ar_n\le\sqrt n$ and
\eqref{eq:mixture}--\eqref{eq:mixture-slope} give
$P(L_n\le t_0+Ar_n)\ge\alpha+r_n/\sqrt n$. By \eqref{eq:mass},
\begin{equation}\label{eq:small-leakage}
 \beta_{\mathsf C}^*(n,\alpha)\ge r_n n^{-1/2}e^{-t_0-Ar_n}.
\end{equation}

If $r_n/\sqrt n>1/A$, let $\rho=(1-\alpha_+)/2$ and $d=\sqrt{v_+/\rho}$.
The full score second moment from \eqref{eq:variance-split} and
Chebyshev's inequality give
$P(L_n\le nD_*+d\sqrt n)\ge 1-\rho\ge\alpha+\rho$.
This threshold is at most $t_0+A(d+Q_I\sqrt{v_+})r_n$. Hence
\begin{equation}\label{eq:large-leakage}
 \beta_{\mathsf C}^*(n,\alpha)
 \ge \rho n^{-1/2}\exp\{-t_0-A(d+Q_I\sqrt{v_+})r_n\},
\end{equation}
where we used $1\ge n^{-1/2}$. Together these estimates include zero
leakage and all finite horizons, proving \eqref{eq:leak-controller}.

For the upper bound in \eqref{eq:leak-fixed}, use the iid action $b$.
The bound \eqref{eq:BE} is $C/\sqrt n$, uniformly over the two choices.
For large enough $n$, a fixed downward shift $m>0$ makes
$P_b(L_n<t_0-m)\le\alpha$ uniformly on $I$. In fact, the decrease in
the normal CDF is at least
$m\varphi(Q_I+1)/\sqrt{nv_+}$ once $m/\sqrt{nv_-}\le1$. Choose $m$
to dominate the Berry--Esseen error. The test accepts every tie at
$t=t_0-m$. The interval bound \eqref{eq:interval} and half-open unit
shells give
\begin{equation}\label{eq:fixed-shells}
 \beta_b^*(n,\alpha)
 \le e^{-t}\sum_{j\ge0} e^{-j}P_b(t+j\le L_n<t+j+1)
 \le C_I n^{-1/2}e^{-t_0}.
\end{equation}
The lower bound in \eqref{eq:leak-fixed} follows for each maximizing
action by \eqref{eq:leak-controller} applied to its one-state
implementation, where $B_n=0$. For any inferior action the gap
$D_*-D_a>0$ is fixed. Uniformly on $I$, $t_0-nD_a$ grows at least
linearly in $n$. Its iid score sum has variance $nv_a$, so Chebyshev
gives $P_a(L_n\le t_0)\ge 1-O(n^{-1})$. This includes a deterministic
score sum. For sufficiently large $n$ the CDF exceeds $\alpha$ by
at least $\rho$, and \eqref{eq:mass} gives the required lower bound.
For the finitely many remaining horizons, use $\beta_a^*\le1$ and
$\beta_a^*\ge (1-\alpha_+)e^{-n\max_{a,y}Z_a(y)}$ and adjust the constants.
The minimum over all fixed actions therefore has both bounds.
Taking the ratio of the explicit prefactors yields \eqref{eq:leak-gain}.

\subsection{Acyclic graphs and fast absorption}\label{sec:consequences}
To prove Corollary~\ref{cor:dag}, let $q_i=\sum_{j\ne i}p_{ij}$.
For $q_i\le 1/2$, centering gives
$(1-q_i)|\mu_{ii}|\le B_\star q_i$. The self-loop contribution to
$\ell_i$ is at most $B_\star^2q_i^2/(1-q_i)\le B_\star^2q_i$, and the
nonself edges contribute at most $B_\star^2q_i$. This includes $q_i=0$.
For $q_i>1/2$, including $q_i=1$, use
$\ell_i\le B_\star^2\le2B_\star^2q_i$. Thus
\begin{equation}\label{eq:dag-leakage}
 B_n\le 2B_\star^2 \E_P\sum_{t=1}^n q_{J_{t-1}}
     =2B_\star^2 \E_P\sum_{t=1}^n \ind_{\{J_t\ne J_{t-1}\}}
     \le 2B_\star^2(K-1).
\end{equation}
The last bound is pathwise because the nonself steps follow a DAG.
The identical estimate holds at every finite time in a continuation
of the same homogeneous kernel, which will be used in
Section~\ref{sec:dag-lower}.

For a controller in $\mathfrak F_n(K,C_\tau)$, the self-loop after
absorption has conditional score mean zero. The entering edge is
still counted as a possible leakage contribution. Consequently
\begin{equation}\label{eq:fast-leakage}
 B_n\le B_\star^2 \E_P(\tau\wedge n)
      \le B_\star^2(\E_P\tau^{3/2})^{2/3}
      \le B_\star^2 C_\tau^{2/3}K^2 .
\end{equation}
This proves the compact-level ceiling in Theorem~\ref{thm:fast-upper}.
For the explicit bound \eqref{eq:fast-main-lower}, use the proof of
\eqref{eq:small-leakage} with the upper bound $r'_n=L K_n\ge
1+\sqrt{B_n}$, where $L=1+B_\star C_\tau^{1/3}\ge1$.
The CDF approximation error is then bounded by $C_0r'_n/\sqrt n$.
Because $K_n=o(\sqrt n)$ and the levels in \eqref{eq:wide} eventually
lie in a fixed compact interval, the same shift argument works with
$Ar'_n$ and gives $\beta_{\mathsf C}^*\ge
K_n n^{-1/2}e^{-t_{0,n}-AL K_n}$. This retains the earlier prefactor
for the specified state-cap regime.

\section{Two-sided error bounds for the exact comparators}\label{sec:comparator}

\begin{proposition}[A common threshold and a global level]\label{prop:OL}
Under \eqref{eq:support}--\eqref{eq:scores}, if $\alpha_n\to1/2$, then
there are constants $M_0,\eta,c_0>0$, independent of the action schedule,
such that eventually every deterministic schedule obeys
\begin{equation}\label{eq:uniform-CDF}
 P(L_n\le t_{0,n}+M_0)\ge\alpha_n+\eta/\sqrt n.
\end{equation}
Consequently
$\beta_{\OL}^*(n,\alpha_n)\ge c_0n^{-1/2}e^{-t_{0,n}}$,
including publicly randomized schedules constrained only at the global
level.
\end{proposition}
\begin{proof}
Fix a deterministic vector $(a_1,\ldots,a_n)$ and put
\[
 M=\#\{i:a_i\notin\M\},\qquad
 \mu=\sum_iD_{a_i},\qquad V=\sum_iv_{a_i},\qquad
 \bar v=\max_{a\in\A}v_a>0.
\]
If inferior actions exist, let
$\Delta=\min_{a\notin\M}(D_*-D_a)>0$.

First suppose $M\le n/2$. Then $nv_-/2\le V\le n\bar v$.
For $q_n\ge0$, $V\le nv_++CM$; for $q_n<0$,
$V\ge nv_--CM$. The identity
$|\sqrt u-\sqrt v|=|u-v|/(\sqrt u+\sqrt v)$ therefore gives, with the
sign of $q_n$ taken into account,
\begin{equation}\label{eq:variance-schedule}
 q_n\sqrt{nv_{b_n}}-q_n\sqrt V
 \ge-C|q_n|M/\sqrt n.
\end{equation}
For $h_n=t_{0,n}+M_0$, the mean gap $nD_* -\mu\ge\Delta M$ absorbs
the last error eventually, since $q_n\to0$. Thus
\[
 h_n-\mu\ge q_n\sqrt V+M_0+\Delta M/2.
\]
If there are no inferior actions, $M=0$ and the same bound without the
gap term follows from the extremal baseline choice. In either case
discard the nonnegative gap term before estimating a normal increment:
\begin{equation}\label{eq:short-increment}
 \frac{h_n-\mu}{\sqrt V}
 \ge q_n+\frac{M_0}{\sqrt{n\bar v}}.
\end{equation}
The third moments are uniformly bounded, so \eqref{eq:BE} gives a
schedule-independent error $B/\sqrt n$. For large $n$, the interval from
$q_n$ to $q_n+M_0/\sqrt{n\bar v}$ lies in $[-1,1]$. Consequently
\[
 P(L_n\le h_n)\ge\alpha_n+
 \frac{\varphi(1)M_0/\sqrt{\bar v}-B}{\sqrt n}.
\]
Choose one fixed $M_0$ large enough to make the numerator at least a
fixed positive $\eta$. The density bound applies only to the displayed standardized increment.

If $M>n/2$, inferior actions exist and
\[
 h_n-\mu\ge\Delta n/2+q_n\sqrt{nv_{b_n}}+M_0\ge\Delta n/4
\]
eventually. Chebyshev's inequality gives
\[
 P(L_n>h_n)\le16\bar v/(\Delta^2n).
\]
This proves \eqref{eq:uniform-CDF} also in this case, since
$\alpha_n\to1/2$. If $V=0$, the upper-tail event is empty and the same
conclusion holds without division by $V$.

Crucially, \eqref{eq:uniform-CDF} holds at one and the same $h_n$ for
every deterministic schedule. Average it over any observation-independent
public seed to obtain the identical bound under the joint experiment.
For any test with the global constraint $\E_P(1-T)\le\alpha_n$,
\begin{equation}\label{eq:acceptance}
 \E_P[T\ind_{\{L_n\le h_n\}}]
 \ge P(L_n\le h_n)-\E_P(1-T)\ge\eta/\sqrt n.
\end{equation}
By the true likelihood identity,
\[
 \E_QT\ge e^{-h_n}\E_P[T\ind_{\{L_n\le h_n\}}]
 \ge\eta e^{-M_0}n^{-1/2}e^{-t_{0,n}}.
\]
Take the infimum over schedules and tests and set $c_0=\eta e^{-M_0}$.
The argument permits arbitrary randomized ties and requires no
conditional-on-seed level restriction.
\end{proof}

The level windows of the achievability theorems all tend to the median,
so this proposition supplies their common lower bound. It also covers every
fixed action, including those with inferior divergence or zero variance.

\begin{corollary}[A two-sided envelope for both comparators]
\label{cor:comparator-envelope}
Whenever $\alpha_n\to1/2$, constants $c_0,C_{\rm fix}>0$ give, eventually,
\begin{equation}\label{eq:comparator-envelope}
 c_0n^{-1/2}e^{-t_{0,n}}
 \le\beta_{\OL}^*(n,\alpha_n)
 \le\beta_{\const}^*(n,\alpha_n)
 \le C_{\rm fix}n^{-1/2}e^{-t_{0,n}}.
\end{equation}
\end{corollary}
\begin{proof}
Combine Proposition~\ref{prop:OL}, \eqref{eq:classes}, and the fixed-action
upper bound \eqref{eq:leak-fixed} on a compact interval around $1/2$.
\end{proof}

\section{Proof of the homogeneous state-count ceiling}\label{width:sec}
Use the physical filtration $\F_k$ through the observation and update
at trial $k$. The fresh channel draw and restriction to $\M$ give
$\E[X_k\mid\F_{k-1}]=0$, $|X_k|\le B_\star$ and
$\E[X_k^2\mid\F_{k-1}]=v_{J_{k-1}}^{\rm row}\in[v_-,v_+]$.
Constants below depend only on the fixed experiment. No lower bound on
nonzero transitions is imposed.

\subsection{An occupation-weighted endpoint estimate}

For a fixed deterministic block length \(m\), let \(g\) be any bounded
real function on the terminal states. Set
\(h_j=R^{m-j}g\), \(M_j=h_j(J_j)\), \(G=\|g\|_\infty\), and write
\(\mu_j\) for the actual law of \(J_j\). The fresh-step state law
makes \(M_j\) a martingale in the full physical filtration. For
\[
 \Psi_j(x)=\sum_i\mu_j(i)|x-h_j(i)|,
\]
Jensen applied to \(h_j=Rh_{j+1}\), followed by
\(\mu_{j+1}=\mu_jR\), gives \(\Psi_j\le\Psi_{j+1}\) pointwise.
Conditionally on \(\F_j\), each summand of
\(\E[\Psi_j(M_{j+1})\mid\F_j]-\Psi_j(M_j)\) is nonnegative.
The anchor with index \(J_j\) is exactly
\(\mu_j(J_j)\E[|M_{j+1}-M_j|\mid\F_j]\).
Consequently,
\begin{equation}\label{width:anchors}
 \sum_{j=0}^{m-1}\E[\mu_j(J_j)|M_{j+1}-M_j|]
 \le \E\Psi_m(M_m)-\E\Psi_0(M_0)\le2G.
\end{equation}
This bound uses the true occupation probabilities, not a uniform
lower bound on individual state probabilities.

Writing \(\Delta M_j=M_{j+1}-M_j\), we have
\[
 \E[W_mg(J_m)]=\sum_{j=0}^{m-1} \E[X_{j+1}\Delta M_j].
\]
To see this, condition the terminal \(g(J_m)\) on
\(\F_{j+1}\), then subtract \(M_j\) by centering the mark;
no independence of the mark and next state is used.
For \(0<r\le1\), on \(\{\mu_j(J_j)\ge r/K\}\) use
\eqref{width:anchors}. The complementary event has probability at most
\(r\) at each time. Cauchy--Schwarz across that part of the time-path
sum, with \(\sum_j \E(\Delta M_j)^2\le G^2\), yields
\begin{equation}\label{width:covariance}
 |\E[W_mg(J_m)]|\le B_\star G\left(\frac{2K}{r}+\sqrt{mr}\right).
\end{equation}

\subsection{Residual variance and Fourier contraction}

Conditional centering and boundedness give
\(\E[e^{aX_k}\mid\F_{k-1}]\le\cosh(aB_\star)\le e^{a^2B_\star^2/2}\)
for real \(a\), by the secant bound for the exponential on
\([-B_\star,B_\star]\). Hence \(W_m\) is subgaussian with parameter \(B_\star\sqrt m\),
and so is \(F=\E[W_m\mid J_m]\) by conditional Jensen.
For \(g(J_m)\) obtained by clipping \(F\) at \(\pm L\sqrt m\),
\[
 \E F^2\le \E[W_mg(J_m)]+\E[F^2\ind_{\{|F|>L\sqrt m\}}].
\]
The tail term is at most \(2m(L^2+2B_\star^2)e^{-L^2/(2B_\star^2)}\).
Choose \(L\) so this is at most \(v_-m/8\), then choose \(r>0\)
with \(B_\star L\sqrt r\le v_-/8\). For a fixed \(M_0\ge1\) sufficiently
large, \(2B_\star L/(r\sqrt{M_0})\le v_-/8\); thus \eqref{width:covariance}
implies \(\E F^2\le 3v_-m/8\) when \(m\ge M_0K^2\).
Since \(\E W_m^2\ge v_-m\), for every deterministic starting state
\begin{equation}\label{width:bridge}
 \E_i\Var(W_m\mid J_m)\ge \tfrac12 v_-m
 \quad (m\ge M_0K^2).
\end{equation}
The only conditioning in \eqref{width:bridge} is on the endpoint of a
block of fixed length.

Now choose \(m=\lceil M_0K^2\rceil\). Under start \(i\), draw \(W'_m\)
independently of \(W_m\) \emph{given} \(J_m\) with the same conditional
law. The difference \(U=W_m-W'_m\) satisfies \(\E_i U^2\ge v_-m\)
by \eqref{width:bridge}. Both marginals are subgaussian, so the union
bound gives \(P_i(|U|>u)\le4e^{-u^2/(8B_\star^2m)}\). For a fixed
\(L_1\) sufficiently large this implies
\(\E_i[U^2\ind_{\{|U|>L_1\sqrt m\}}]\le v_-m/2\), uniformly in \(i\).
For \(|t|\le1/(L_1\sqrt m)\), the conditional characteristic function
\(\phi_j=\E_i[e^{itW_m}\mid J_m=j]\) at each possible endpoint satisfies
\[
 \E_i[1-|\phi_{J_m}|^2]=\E_i[1-\cos(tU)]
 \ge \tfrac14t^2\E_i[U^2\ind_{\{|U|\le L_1\sqrt m\}}]
 \ge v_-mt^2/8.
\]
Time homogeneity gives
\((A(t)^m)_{ij}=\E_i[e^{itW_m}\ind_{\{J_m=j\}}]\).
Using \(1-|\phi|\ge(1-|\phi|^2)/2\) in the row sums yields
\(\|A(t)^m\|_\infty\le 1-v_-mt^2/16\).
This holds on \(|t|\le \epsilon_0/K\) for
\(\epsilon_0\le\min(1,[L_1\sqrt{M_0+1}]^{-1})\).
Residual powers have norm at most one since \(|A(t)|\le R\)
entrywise. Splitting \(k\) into full blocks and a residual part
proves \eqref{width:damping}, with uniform prefactor because \(mt^2\)
is bounded on this interval.

\paragraph{Resonance at the boundary scale.}
Consider a fixed action with two equally likely \(P\) symbols and
centered scores \(X=\pm h\), \(h>0\). This is a full-support
experiment by taking \(D_*=\log\cosh h\) and \(Q=P e^{-D_*-X}\).
Let the controller use the constant action and add the score sign
modulo \(K\). At \(t=2\pi/(hK)\), the phase \(e^{itW_m}\) is determined
by \(J_m-J_0\) modulo \(K\), and \(\|A(t)^m\|_\infty=1\) for every
\(m\). Thus a uniform damping interval of larger order than \(1/K\)
is not possible in general. This is a resonance of the state kernel,
not an adaptive testing gain.

\subsection{Comparison with the Gaussian variance mixture}

For \(|t|\le \epsilon_0/K\), set
\(\gamma=v_-/2\), \(D(t)=\operatorname{diag}(e^{-v_i^{\rm row} t^2/2})\),
\(B(t)=D(t)R\), and \(f_m=B(t)^m\ind\).
Then \(0\le f_m\le e^{-\gamma mt^2}\ind\) and
\(\nu f_n=\E_P e^{-t^2V_n^{\rm row}/2}\).
The identities
\[
 f_{m+1}-f_m=B(t)^m(B(t)\ind-\ind),\qquad
 R f_m=D(t)^{-1}f_{m+1}
\]
give
\begin{equation}\label{width:drift}
 \|f_{m+1}-f_m\|_\infty+\|(R-I)f_m\|_\infty
 \le C t^2e^{-\gamma mt^2}.
\end{equation}
To bound edge gradients, write
\(u_m(i)=\sum_\ell|f_m(i)-f_m(\ell)|\), summing over the states.
The anchor \(\ell=i\) gives the absolute jump; all other anchors
admit supporting slopes of magnitude at most one. Hence
\[
 \sum_j R_{ij}|f_m(j)-f_m(i)|
 \le (R u_m-u_m)(i)+K|(R-I)f_m(i)|.
\]
Moreover \(0\le u_m\le K e^{-\gamma mt^2}\ind\) and
\(\|u_{m+1}-u_m\|_\infty\le2K\|f_{m+1}-f_m\|_\infty\).
For \(m_k=n-1-k\), telescope the state expectations of
\(u_{m_k}(J_{k+1})-u_{m_k}(J_k)\) over any interval
\(p\le k\le q\le n-1\). The final boundary is bounded by
\(K e^{-\gamma(n-1-q)t^2}\); all changes of anchors and the drift
error are bounded by \(CK\sum_{m\ge n-1-q}t^2e^{-\gamma mt^2}\)
using \eqref{width:drift}. Therefore
\begin{equation}\label{width:edge}
 \sum_{k=p}^q \E|f_{m_k}(J_{k+1})-f_{m_k}(J_k)|
 \le C K e^{-\gamma(n-1-q)t^2}.
\end{equation}
The bound holds for every starting law at \(p\), scales by mass for a
nonnegative subprobability row, and is immediate at \(t=0\).

The row sums of \(A(t)-B(t)\) are \(O(|t|^3)\) by the genuine
centered row moments and its entries are bounded by \(CR_{ij}|t|\).
In the identity
\[
 \nu(A(t)^n-B(t)^n)\ind
 =\sum_{k=0}^{n-1}\nu A(t)^k(A(t)-B(t))f_{m_k},
\]
split each row into its row-sum contribution at \(f_{m_k}(i)\)
and the edge differences. The row-sum contributions are bounded
by \(Cn|t|^3e^{-c'nt^2}\) by \eqref{width:damping} and the bound on
\(f_{m_k}\). For \(k<d=\lfloor n/2\rfloor\), use
\(|\nu A(t)^k|\le\nu R^k\) entrywise and apply \eqref{width:edge} over
this first interval, where \(n-1-q=n-d\).
For \(k\ge d\), instead dominate each row by
\(|\nu A(t)^d|R^{k-d}\) and use \eqref{width:edge} with the initial
mass \(\||\nu A(t)^d|\|_1\le C e^{-cdt^2}\).
Together, reducing \(c'>0\) if necessary,
\begin{equation}\label{width:fourier}
 |\E_Pe^{itW_n}-\E_P e^{-t^2V_n^{\rm row}/2}|
 \le C(n|t|^3+K|t|)e^{-c'nt^2}
 \qquad (|t|\le \epsilon_0/K).
\end{equation}
The reference distribution for \(W_n/\sqrt n\) has bounded density
\((2\pi v_-)^{-1/2}\), since its Gaussian variances lie in
\([v_-,v_+]\). In Esseen's smoothing inequality for a bounded-density reference~\cite[Chap.~II, Theorem~2a, (8)--(9)]{Esseen}, both CDFs have mass one, the reference is continuously differentiable and the integral below is finite by \eqref{width:fourier}. We take the cutoff \(T=\epsilon_0\sqrt n/K\). The density remainder is \(O(1/T)\),
and \eqref{width:fourier} bounds the characteristic integral by
\[
 \frac C{\sqrt n}\int_{\mathbb R}(u^2+K)e^{-c'u^2}\,du .
\]
This proves \eqref{width:cdf}. Left limits give the same estimate for
the strict CDF.

\subsection{Conversion at compact interior testing levels}
Fix $I\subset(0,1)$ compact. Use the actual transcript likelihood
$L_n=nD_*+W_n$ of \eqref{eq:LLR} and the accepted-mass bound
\eqref{eq:mass}. Let $Q_I=\max_{\alpha\in I}|q_\alpha|$, and take
$\delta=t_0-nD_*$ from \eqref{eq:t0}. For every $V\in[nv_-,nv_+]$,
the branch rule \eqref{eq:branches} gives
\[
 \Phi(\delta/\sqrt V)\ge \alpha .
\]
Indeed, if $q_\alpha\ge0$ then $\delta=\sqrt{nv_+}\,q_\alpha$ and
$\sqrt V\le\sqrt{nv_+}$. If $q_\alpha<0$ then
$\delta=\sqrt{nv_-}\,q_\alpha$ and the larger denominator makes the
negative argument no smaller than $q_\alpha$.

Write $M_I=Q_I\sqrt{v_+}+1$.
For every $V\in[nv_-,nv_+]$ and $|x|\le M_I\sqrt n$,
\[
 \frac{1}{\sqrt V}\varphi(x/\sqrt V)\ge
 \frac{d_I}{\sqrt n},\qquad
 d_I=\frac{\varphi(M_I/\sqrt{v_-})}{\sqrt{v_+}}>0.
\]
Choose a fixed $D_I>0$ such that $d_I D_I-C\ge1$, where $C$
is the constant in \eqref{width:cdf}. If $D_I K\le\sqrt n$, the segment
$[\delta,\delta+D_IK]$ stays in the displayed density range.
The mixture CDF there increases by at least $d_I D_I K/\sqrt n$.
The uniform CDF error in \eqref{width:cdf} thus yields
\[
 P(L_n\le t_0+D_IK)\ge \alpha+K/\sqrt n .
\]
Using \eqref{eq:mass}, this gives
$\beta_{\mathsf C}^*(n,\alpha)\ge K n^{-1/2}e^{-t_0-D_IK}$.

If $D_IK>\sqrt n$, put $\overline\alpha=\max I<1$ and
$u=\sqrt{2nv_+/(1-\overline\alpha)}$. The martingale variance bound
$\E_P W_n^2\le nv_+$ gives
$P(W_n\le u)\ge(1+\overline\alpha)/2$.
Thus the excess over $\alpha$ is at least
$(1-\overline\alpha)/2$, while
\[
 (nD_*+u)-t_0=u-\delta
 \le\left(\sqrt{2v_+/(1-\overline\alpha)}+Q_I\sqrt{v_+}\right)\sqrt n
 < C_I K .
\]
Use \eqref{eq:mass} at $nD_*+u$ for the second regime. Both regimes
give \eqref{width:interior-error}. The fixed-action upper bound
\eqref{eq:leak-fixed}, proved by the feasible threshold and half-open
unit shells in \eqref{eq:fixed-shells}, uses the same $t_0$ and
$\alpha$. Dividing, the $n^{-1/2}$ factors cancel. Then
\eqref{eq:classes} supplies the ceiling for the public open-loop
optimum as well. The calculation treats every feasible test and does
not discard ties or lattice atoms. This proves
Theorem~\ref{thm:hom-width}.

\section{A homogeneous absorbing controller}\label{sec:hom}

For this section suppress the subscript $n$ in $K,b,o,s,\delta,t_0$.
Choose a fixed $b_0$ strictly larger than every absolute centered score
$|Z_a(y)-D_*|$ for $a\in\{a_-,a_+\}$ and $y\in\Y$, and put
\begin{equation}\label{eq:bit}
 \xi_b(y)=Z_b(y)-D_*,\qquad \gamma_b=v_b/b_0,\qquad
 k_b(\epsilon\mid y)=\frac{1+\epsilon\xi_b(y)/b_0}{2},
 \quad \epsilon\in\{-1,+1\}.
\end{equation}
Under $P_b$, this fresh output-dependent random bit is fair. More precisely,
\begin{equation}\label{eq:conditional-bit}
 P(B=\epsilon)=\tfrac12,\quad
 p_b^\epsilon(y):=P(Y=y\mid B=\epsilon)
       =P_b(y)(1+\epsilon\xi_b(y)/b_0),\quad
 \E[\xi_b(Y)\mid B=\epsilon]=\epsilon\gamma_b.
\end{equation}
All entries of $p_b^\epsilon$ are strictly positive. Since $\xi_b$ is
nonconstant, both conditional variances
$v_{b,\epsilon}=\Var(\xi_b(Y)\mid B=\epsilon)$ are strictly positive.
Their minimum over the two bits and two possible baselines is positive.

\subsection{Actual states, actions, and update timing}
Put $w=\lfloor(K-1)/2\rfloor$. For all sufficiently large $n$, $w\ge1$
and $w\ge K/3$. Use precisely the $2w+1\le K$ states
$\{-w,\ldots,w\}$, initially $J_0=0$. At step $i$ the action selected
from the pre-observation state is
\begin{equation}\label{eq:hom-action}
 A_i=\begin{cases}
 o,&J_{i-1}=sw,\\
 b,&\text{otherwise}.
 \end{cases}
\end{equation}
If $|J_{i-1}|<w$, draw $B_i$ with kernel \eqref{eq:bit} after observing
$Y_i$, and set $J_i=J_{i-1}+B_i$. If $J_{i-1}=\pm w$, keep that state
forever and draw no further controller bits. Thus the favorable endpoint
$sw$ permanently changes the action to $o$, while the other endpoint
keeps $b$. A hit after observation $k$ switches the action only from
observation $k+1$, leaving exactly $n-k$ post-hit observations.
Both endpoints are included in the stated count. The kernels are
independent of time, with $n,\alpha_n$ entering only through the fixed design.

\subsection{Condition only on the actual stopped prefix}
Let $\tau=\inf\{i:|J_i|=w\}$ for the fair walk continued until absorption
and let $k=\tau\wedge n$. The conditioning variable $\Xi$ is the actual
bit word $\epsilon=(\epsilon_1,\ldots,\epsilon_k)$ up to absorption or
$n$, together with its hit/no-hit designation. A hit word has all earlier
partial sums in $(-w,w)$ and final sum $\pm w$. A no-hit word has length
$n$ and every partial sum in $(-w,w)$. Thus a hit at $n$ and no hit at
$n$ are distinguished.

For a valid word, let $c(\epsilon)=o$ on a favorable hit and $b$
otherwise. The actual joint probability factors exactly as
\begin{equation}\label{eq:prefix-joint}
 P(\Xi=\epsilon,Y^n=y^n)
 =\prod_{i=1}^k P_b(y_i)k_b(\epsilon_i\mid y_i)
     \prod_{i=k+1}^nP_{c(\epsilon)}(y_i).
\end{equation}
The validity of the word imposes no additional restriction on the $y_i$.
Summing over outputs gives $P(\Xi=\epsilon)=2^{-k}$, so the conditional
law is the normalized product
\begin{equation}\label{eq:prefix-product}
 P(Y^n=y^n\mid\Xi=\epsilon)
 =\prod_{i=1}^k p_b^{\epsilon_i}(y_i)
     \prod_{i=k+1}^nP_{c(\epsilon)}(y_i).
\end{equation}

For comparison, construct a \emph{virtual} all-baseline sequence of iid
pairs $(Y_i^0,B_i^0)$ with law $P_b(y)k_b(\epsilon\mid y)$ and apply
the identical stopping functional to its bits. It has the same stopped
word weights $2^{-k}$. Conditional on a hit word, sum out all future
bits using $\sum_\epsilon k_b(\epsilon\mid y)=1$. Its conditional
output law is therefore \eqref{eq:prefix-product} with $b$ in place of
$c(\epsilon)$ in the second product. The unconditional virtual score
sum is the ordinary iid all-baseline sum. The analysis conditions only on the stopped prefix. The all-baseline
experiment supplies the comparison distribution.

Conditional on every word, all $n$ true score summands are independent.
The common conditional mean in the controller and virtual experiments is
\begin{equation}\label{eq:conditional-mean}
 nD_*+\gamma_b\sum_{i=1}^k\epsilon_i.
\end{equation}
The pre-hit variances are $v_{b,\epsilon_i}$, and the post-hit variances
are $v_b$ or $v_o$. Hence for fixed constants $0<c<C<\infty$, both
conditional total variances are between $cn$ and $Cn$, even for
$k=n-1$, $k=n$, or no hit. Conditional third absolute central moments
are uniformly bounded. The full $n$-term conditional Berry--Esseen and
interval estimates \eqref{eq:BE}--\eqref{eq:interval} apply uniformly to
every word.

\subsection{The favorable side and every late hit}
For the symmetric walk, bounded stopping of $J_i^2-i$ gives
$\E(\tau\wedge N)=\E J_{\tau\wedge N}^2\le w^2$.
Monotone convergence yields $\E\tau\le w^2<\infty$, hence absorption
occurs almost surely. Dominated convergence of the bounded squared
state then gives
\begin{equation}\label{eq:ruin}
 \E\tau=w^2,\qquad P(J_\tau=+w)=P(J_\tau=-w)=\tfrac12.
\end{equation}
Consequently
\begin{equation}\label{eq:early}
 P(J_\tau=sw,\ \tau\le n/2)
 \ge\tfrac12-2w^2/n=\tfrac12-o(1).
\end{equation}
This gives positive mass to the early favorable event. The comparison
below also includes all later paths.

Choose $C_\Phi<\infty$ such that
$|\Phi^{-1}(u)|\le C_\Phi|u-1/2|$ for $|u-1/2|\le1/4$, and let
$\gamma_{\min}=v_-/b_0>0$. For example choose
\begin{equation}\label{eq:a0}
 0<a_0\le\frac{\gamma_{\min}}{12 C_\Phi\sqrt{v_+}}.
\end{equation}
The narrow window and $w\ge K/3$ imply, eventually,
\begin{equation}\label{eq:distance}
 |\delta|\le\gamma_b w/4.
\end{equation}
On a favorable hit at $k$, write
\[
 x=\delta-s\gamma_bw,\qquad
 V_b=V_{\rm pre}+(n-k)v_b,\qquad
 V_o=V_{\rm pre}+(n-k)v_o.
\]
Both conditional distributions have the mean in
\eqref{eq:conditional-mean}, with bit sum $sw$.

If $\alpha_n<1/2$, the reference displacement is negative but satisfies
$\delta>-\gamma_bw$, so $x=\delta+\gamma_bw>0$.
The favorable endpoint is $-w$, and switching raises the future variance
from $v_-$ to $v_+$. This decreases $\Phi(x/\sqrt V)$.
If $\alpha_n\ge1/2$, $\delta<\gamma_bw$ and
$x=\delta-\gamma_bw<0$. The favorable endpoint is $+w$ and switching
lowers the variance, again decreasing the Gaussian CDF. Thus on every
favorable hit, including arbitrarily late ones,
\begin{equation}\label{eq:Gaussian-order}
 G_b(t_0\mid\Xi)-G_{\homog}(t_0\mid\Xi)
 =\Phi(x/\sqrt{V_b})-\Phi(x/\sqrt{V_o})\ge0.
\end{equation}
It is zero when $k=n$. On an unfavorable hit or no hit the actual
conditional laws coincide exactly.

For an early favorable hit, $|V_o-V_b|\ge n(v_+-v_-)/2$ and
$|x|\ge3\gamma_bw/4$. Since $x=O(K)=o(\sqrt n)$ and
$V\in[cn,Cn]$, differentiation gives a uniform quantitative bound:
\begin{equation}\label{eq:derivative}
 \frac{\partial}{\partial V}\Phi(x/\sqrt V)
 =-\frac{x}{2V^{3/2}}\varphi(x/\sqrt V),\qquad
 G_b(t_0\mid\Xi)-G_{\homog}(t_0\mid\Xi)
 \ge c_1K/\sqrt n.
\end{equation}
Average \eqref{eq:Gaussian-order} over \emph{all} words and use
\eqref{eq:early}--\eqref{eq:derivative} only to obtain a strictly
positive lower bound. The resulting Gaussian CDF difference is at least
$c_2K/\sqrt n$.

The ordering applies to the conditional Gaussian CDFs. For both strict
and weak CDFs, the uniform approximation errors
give, after averaging the common word weights,
\begin{equation}\label{eq:hom-CDF-diff}
 P_b(L_n<t_0)-P_{\homog}(L_n<t_0)
 \ge c_2K/\sqrt n-2B/\sqrt n.
\end{equation}
The uniform error accounts for every late word. By iid baseline
Berry--Esseen, $P_b(L_n<t_0)=\alpha_n+O(n^{-1/2})$. As $K\to\infty$,
\eqref{eq:hom-CDF-diff} supplies the strict margin
$P_{\homog}(L_n<t_0)\le\alpha_n-d_{\homog}K/\sqrt n$.
The conditional interval estimate, averaged over every word, supplies the
second hypothesis of Lemma~\ref{lem:transfer}. That lemma proves
\eqref{eq:hom-upper}; Proposition~\ref{prop:OL} proves its comparator,
completing Theorem~\ref{thm:hom}.

For completeness, Remark~\ref{rem:quantile} and \eqref{eq:distance} give
the exact-cutoff distances
\begin{equation}\label{eq:exact-distance}
 \begin{cases}
 \lambda_{b,n}-nD_*+\gamma_bw\ge\gamma_bw/2,&s=-1,\\
 \lambda_{b,n}-nD_*-\gamma_bw\le-\gamma_bw/2,&s=+1,
 \end{cases}
\end{equation}
eventually. Thus the variance direction is also correct relative to an
exact baseline cutoff, since its $O(1)$ localization error preserves an
order-$K_n$ distance.

\subsection{Leakage of the actual walk}\label{sec:calibration}
Every transient departure edge uniquely identifies its update bit.
By \eqref{eq:conditional-bit}, its conditional mean under $P$ is
$\pm\gamma_b$, including the step that enters an absorbing endpoint.
The subsequent self-loops have mean zero. Thus
\begin{equation}\label{eq:walk-leakage}
 B_n=\gamma_b^2\sum_{t=1}^n P(\tau\ge t)
     =\gamma_b^2\E_P(\tau\wedge n).
\end{equation}
The bounded stopping calculation preceding \eqref{eq:ruin} gives
$\E_P(\tau\wedge n)=\E_P J_{\tau\wedge n}^2\ge w^2P(\tau\le n)$.
Since $\E_P\tau=w^2$, Markov's inequality yields
\begin{equation}\label{eq:walk-leakage-bounds}
 \gamma_b^2w^2(1-w^2/n)\le B_n\le\gamma_b^2w^2 .
\end{equation}
In the original subcritical regime, $w\asymp K_n=o(\sqrt n)$ and
$\gamma_b$ belongs to a fixed pair of positive numbers, so
$B_n\sim\gamma_b^2w^2$ and $B_n=\Theta(K_n^2)$. Fixed proportional
state scaling in Section~\ref{sec:matching} has the same orders.
Equation~\eqref{eq:gain}, which uses the genuine public open-loop
lower envelope, and Theorem~\ref{thm:leakage} together yield
$\Theta(\sqrt{B_n})$ gain for this walk against each comparator
on \eqref{eq:narrow}. This calibration uses a cyclic walk with an
absorption budget. In the whole cyclic class, even two states can
give $B_n$ proportional to $n$: use a fixed maximizing action and
update to one of two states according to the fair bit in
\eqref{eq:bit}. Each edge then has squared conditional mean
$\gamma_b^2$.

\section{Acyclic controllers: upper and lower bounds}\label{sec:dag-lower}

\subsection{A total-vertex sensitivity estimate}
The raw leakage bound \eqref{eq:dag-leakage} is the second-moment
input for the improved ceiling. A smaller ceiling near the median
requires retaining the signed correlation between the conditional mean
and the occupation-dependent reference variance, rather than just
bounding $\E_P|M_n|$. We first establish an auxiliary estimate on a
strictly acyclic graph. The split/merge framework is adapted from
Braverman, Garg, and Zamir~\cite[Section 5.1 and Lemma 5.3]{BGZ}; we
include the arbitrary-weight argument and the moment estimate.

\begin{lemma}[Sensitivity in terms of total vertices]\label{lem:dag-sensitivity}
Consider a finite directed acyclic Markov graph with at most $S$ vertices,
including its terminal vertices, and with every path ending at a terminal.
The initial law is parameter-independent. Suppose the positive transition
probabilities $P_{ij}(\theta)$ are differentiable at zero, with fixed
support in a neighborhood of zero, and satisfy
\[
 d_{ij}=P_{ij}'(0)/P_{ij}(0),\qquad |d_{ij}|\le D,\qquad
 \sum_j P_{ij}(0)d_{ij}=0
\]
at every nonterminal vertex. For an event $E$ specifying a set of terminal
vertices,
\begin{equation}\label{eq:dag-sensitivity}
 \left|\left.\frac{d}{d\theta}\Pr_\theta(E)\right|_{\theta=0}\right|
 \le \sqrt{2}\,D(S+1)^{1/3}.
\end{equation}
There is no lower bound on a positive transition probability and no
restriction on outdegree or maximum layer width.
\end{lemma}
\begin{proof}
Add an artificial root with parameter-independent edges to the initial
vertices. It has zero edge scores. Finite path differentiation identifies
the derivative as the expected sum of edge scores on the event $E$.
For $D=0$ this is zero; otherwise normalize the scores by $D$ and
write $R$ for their cumulative sum. For each positive-mass vertex $i$,
let $p_i$ be its probability of being visited and $x_i$ the conditional
mean of $R$ on arrival. Each vertex is visited at most once. On the edge
$i\to j$ the mass is $p_i P_{ij}(0)$ and its mean is $x_i+d_{ij}/D$,
since the next transition is independent of the incoming path given $i$.
At each downstream vertex the incoming means are averaged with the
incoming masses. Therefore the absolute event derivative divided by $D$
is bounded by $\sum_{j\text{ terminal}}p_j|x_j|$.

\emph{Lattice encoding.}
For a real $x$, let $c(x)$ be unit mass at the adjacent integers
$\lfloor x\rfloor,\lfloor x\rfloor+1$, with respective weights
$1-\{x\},\{x\}$, where $\{x\}$ is the fractional part. Its mean is
$x$ and its absolute first moment is $|x|$. At integers it is a point
mass. Work on the integer lattice (all operations have finite support).
A split takes a portion $u$ at an integer $j$ and puts $u/2$ at each of
$j-1,j+1$. A merge collects portions of mass with integer barycenter $l$
and puts the collected mass at $l$. Both preserve mass and barycenter.
Any finite submass of size $p>0$ and mean $x$ can be converted by merges
to $p c(x)$: whenever its support extremes have a gap at least two,
choose an integer strictly between them and merge portions of the two
extremes to that integer, exhausting at least one extreme. The integer
support diameter decreases strictly until it is at most one. Mass and
barycenter then determine the representation. A zero submass needs no move.

Process the augmented DAG in topological order, starting with unit mass
at zero. Merge incoming pieces at $i$ to $p_i c(x_i)$. At a nonterminal,
split each of its at most two occupied integers, for a total of at most
two splits. The resulting submass is
$\tfrac12p_i c(x_i-1)+\tfrac12p_i c(x_i+1)$, because integer translation
commutes with rounding. Write $r_j=P_{ij}(0)$ and $e_j=d_{ij}/D$.
The outgoing means are $x_i+e_j$ and $\sum_j r_je_j=0$. Allocate to
edge $j$ the submass
\[
 p_i r_j\left[\frac{1-e_j}{2}c(x_i-1)+\frac{1+e_j}{2}c(x_i+1)\right].
\]
All allocations are nonnegative, sum to the available split mass,
and have the required means. Merge each to $p_i r_j c(x_i+e_j)$.
One may tag the selected portions for accounting; all operations remain
valid on the untagged total lattice mass. At terminal vertices merge the
incoming pieces without further splits. This produces the terminal
absolute first moment $\sum_jp_j|x_j|$ using at most $2(S+1)$ splits
and finitely many merges.

\emph{Commuting a merge past a split.}
Suppose a merge of mass $a$ into integer $l$ is followed by a split of
mass $u$ at $j$. Omit from the merge any mass already at $l$. If $j\ne l$,
the split is feasible before the merge, since the mass available after
the merge excludes the portions already selected by that merge. Doing
the split first and then the same merge gives the same final configuration.
If $j=l$, select a proportional portion of the incoming merge of size
$b=\min(a,u)$, with barycenter $l$ and support excluding $l$.
When $b>0$, normalize it and center its support at zero. Its top half
(in mass, splitting atoms if needed) has average at least $1$: if at
least half the mass is positive this follows from integer support; otherwise
the bottom half has average at most $-1$ and the total mean is zero.
Interpolate between the top-half allocation and half of each atom to
obtain a half-mass portion with mean exactly $1$; the complementary
half has mean $-1$. Undo the normalization and translation. Before
the original merge, split $u-b$ from the existing mass at $l$, which is
feasible because $u$ did not exceed that existing mass plus $a$. Merge
$a-b$ incoming mass into $l$ and the two selected half-portions into
$l-1,l+1$. This reproduces exactly the original output configuration
with at most one split followed by at most three merges. Zero amounts
are omitted. The operation also covers $b=0$.

Successively move the first split past all earlier merges, then the next
split, and so on. Each split crosses finitely many merges; the
interchange never increases the split count and preserves the suffix
configuration. The resulting execution has all splits before all merges.
Each merge decreases or preserves the absolute first moment by convexity,
so it suffices to bound that moment after the pure split execution.

\emph{Two-particle estimate.}
Fix this deterministic execution of $L$ splits, with mass $u_l$ split
at move $l$. Realize its mass distribution as the law of a particle:
at the selected integer move with the probability equal to the selected
fraction of mass at that integer, using a fresh fair unit step if moving.
Otherwise stay. Let $Z,Z'$ be independent particles following the same
schedule with independent coins. They are martingales starting at zero.
Writing $U=\sum_{l=1}^L u_l$, we have
\[
 \E Z_L^2=U,\qquad \E|Z_L-Z'_L|\le\sqrt{2U}.
\]
At any pair of starting locations the difference has conditional mean
equal to its old value, hence its expected absolute value cannot decrease.
If both start at the split site and both move, the old difference is
zero and the expected new absolute difference is $1$. If exactly one
moves from that pair of sites the increase is also $1$, and if neither
moves it is zero. The unconditional probability that both move at step
$l$ is $u_l^2$ by independence. Thus the unconditional expected absolute
difference increases by at least $u_l^2$ at that step. Telescoping and
Cauchy--Schwarz give
\[
 \sum_l u_l^2\le\sqrt{2U},\qquad U^2\le L\sum_l u_l^2\le L\sqrt{2U}.
\]
For $U>0$ this implies $U\le(\sqrt{2}L)^{2/3}$, with the zero case
trivial. Therefore $\E|Z_L|\le 2^{1/6}L^{1/3}$. Using $L\le2(S+1)$
and undoing the normalization proves \eqref{eq:dag-sensitivity}.
No conditioning of a simple random walk on a random length is involved.
\end{proof}

\subsection{A single auxiliary deadline and its deterministic-time return}
Fix the physical horizon $n$ and its homogeneous controller on at most
$K$ states whose nonself graph is acyclic. Extend precisely its same
kernels under $P$ beyond $n$ for analysis only. The first $n$ trials
remain the actual experiment. Equations \eqref{eq:mean-mart} and
\eqref{eq:dag-leakage} hold at every deterministic time $t$ of this
continuation, so $\E_P M_t^2\le2B_\star^2(K-1)$, uniformly in $t$.
For all $t\ge0$ set
\[
 W_t=v_-+\frac1n\sum_{s=1}^t(v_{J_{s-1}}-v_-),\qquad g(w)=w^{-1/2}.
\]
Then $W_n=V_n^0/n$, $W_t\ge v_-$, and
\begin{equation}\label{eq:dag-weight-lip}
 |g(W_t)-g(W_s)|\le C|t-s|/n,
\end{equation}
by the derivative of $g$ on $[v_-,\infty)$ and the bounds on $v_i$.
The shift by $v_-$ is kept also for random horizons shorter than $n$.

For $1\le m\le n$ let $T_m$ be a deadline through the $m$th Bernoulli
success of probability $m/n$, independent of the physical chain.
Only the marginal of $T_m$ is used in the following definition:
\[
 U_m=\E[M_{T_m}g(W_{T_m})],\qquad U^{\rm det}=\E_P[M_ng(W_n)].
\]
All auxiliary expectations at zero tilt use the actual $P$-chain.
Different deadlines may be coupled for analysis; their joint law is
not part of the definition of $U_m$. In particular $T_n=n$ almost
surely and $U_n=U^{\rm det}$.
\begin{lemma}[Single-clock estimates]\label{lem:dag-single}
For every $1\le m\le n$,
\[
 |U^{\rm det}-U_m|\le C\sqrt{K/m},\qquad
 |U_m|\le C(Km+3)^{1/3}.
\]
The constants depend only on the fixed experiment.
\end{lemma}
\begin{proof}
\emph{Independent negative-binomial time and its return.}
Take independent Bernoulli coins with success probability $p=m/n$,
independent of the entire continued state chain. Let $T_m$ be the number
of trials through the $m$th success. It is a sum of $m$ independent
geometric variables supported on the positive integers, so
\[
 \E T_m=n,\qquad \Var T_m=m(1-p)/p^2\le n^2/m,\qquad
 \E|T_m-n|\le n/\sqrt m.
\]
Write $G_t=g(W_t)$. For deterministic $t\ge n$, martingale orthogonality
with the earlier-time multiplier $G_n$ gives
$\E_P(M_tG_t-M_nG_n)=\E_P[M_t(G_t-G_n)]$.
For $t<n$ orthogonality with $G_t$ instead gives
$\E_P(M_tG_t-M_nG_n)=\E_P[M_n(G_t-G_n)]$.
These identities use measurability at the earlier time; they require no
independence of the score and the occupation. The uniform second-moment
bound and \eqref{eq:dag-weight-lip} show that for every finite $t$,
\[
 |\E_P[M_tG_t]-\E_P[M_nG_n]|\le C\sqrt K\,|t-n|/n.
\]
Average over the independent $T_m$, using $G_t\le v_-^{-1/2}$ and the
uniform second moment for absolute integrability. This yields
\begin{equation}\label{eq:dag-return}
 |\E[M_{T_m}g(W_{T_m})]-\E_P[M_ng(W_n)]|\le C\sqrt{K/m}.
\end{equation}
Expectations involving $T_m$ here and below include its independent law.
Both time directions and every physical residence time are covered;
there is no substitution of eventual physical absorption for time $n$.

\emph{Auxiliary terminal probability.}
Perturb the physical state kernel purely analytically by
\[
 p_{ij}(\theta)=p_{ij}(1+\theta\mu_{ij}),\qquad
 |\theta|B_\star<1/2.
\]
This preserves row sums by \eqref{eq:edge-centering} and preserves
support. The initial law and the reference values $v_i$ are held fixed.
This parameter is not a change of either physical hypothesis. For $z\ge0$
define
\[
 f_{m,z}(\theta)=\E_{\theta,T_m}\exp\left[-\frac z n
                 \sum_{s=1}^{T_m}(v_{J_{s-1}}-v_-)\right].
\]
For fixed $n,m$ the horizon has a positive exponential moment (including
the deterministic case $p=1$). The time-$t$ density relative to the
unperturbed chain is $\prod_{s=1}^t(1+\theta\mu_{J_{s-1},J_s})$,
whose derivative is bounded by $B_\star t\exp(B_\star|\theta|t)$.
A sufficiently small neighborhood, possibly dependent on $n,m$, supplies
an integrable bound; the occupation exponential is at most one.
Dominated differentiation conditional on $T_m$ therefore yields
\begin{equation}\label{eq:dag-transform}
 f_{m,z}'(0)=\E\left[M_{T_m}\exp\left(-\frac z n
                 \sum_{s=1}^{T_m}(v_{J_{s-1}}-v_-)\right)\right].
\end{equation}
This includes the score of the last trial. Only the edge mean martingale
is being tilted, not the actual record likelihood of \eqref{eq:LLR}.

Represent $f_{m,z}(\theta)$ as the terminal success probability of an auxiliary
homogeneous chain on states $(i,r)$ with $i$ a physical state and
$r\in\{0,\ldots,m-1\}$, and two terminal labels (success and failure).
Start with the physical initial law and $r=0$. At $(i,r)$, first survive
with probability $k_i=\exp[-z(v_i-v_-)/n]$, or enter failure if not.
On survival, draw the physical transition using $p_{ij}(\theta)$, then
an independent advance coin of probability $p$. If that coin succeeds
at $r=m-1$, enter success. Otherwise keep $j$ as the physical coordinate
and increase $r$ by one on a success, or keep $r$ on a failed coin.
Conditioning on the independent horizon and the physical path gives
exactly $f_{m,z}(\theta)$: survival through and including the final trial
contributes its occupation factor. A physical absorbing state still
contributes $v_i$ on every trial until that independent cutoff.

All nonterminal nonself edges increase the physical topological order
or the phase index, and never decrease either. Thus deleting self-loops
gives a DAG with at most $Km+2$ vertices, including both terminals.
All the auxiliary phases are counted for applying the sensitivity lemma;
none are part of the actual $K$-state controller, and no free clock is
being supplied to it. Every positive auxiliary edge is independent of
$\theta$ or a nonnegative weighted sum of physical transition probabilities
with parameter-independent weights (including the aggregated last-success
edge). Its relative derivative at zero has magnitude at most $B_\star$.
For a nonterminal auxiliary vertex $u$, write $q_u(\theta)$ for its total
nonself exit probability. It is at least $p>0$, since its self-loop
probability is at most $1-p$. Its relative derivative is a convex
average of the positive nonself relative derivatives and so is bounded
by $B_\star$. The embedded exit chain with probabilities
\[
 \widetilde p_{uv}(\theta)=p^{\rm aux}_{uv}(\theta)/q_u(\theta),
 \qquad v\ne u,
\]
has the same terminal success probability for every $\theta$ in the
neighborhood, by exact geometric summation of the self-loops. Each
relative derivative of an embedded exit is a difference of two relative
derivatives bounded by $B_\star$, and hence is bounded by $2B_\star$;
its outgoing mean is zero because the embedded row sums to one.
The embedded graph is strictly acyclic and all paths terminate. Zero
probability edges and unreachable vertices can be omitted. Apply
Lemma~\ref{lem:dag-sensitivity} with $S\le Km+2$ to conclude
\begin{equation}\label{eq:dag-uniform-z}
 |f_{m,z}'(0)|\le C B_\star(Km+3)^{1/3}\qquad(z\ge0).
\end{equation}
The estimate is uniform in finite $z$, the original holding probabilities,
and $n,m$. In particular no inverse power of the auxiliary exit
probability appears. This terminal calculation is an exact transform of
the independent horizon, not of the physical eventual absorption time.

\emph{Laplace integral.}
Use the identity $w^{-1/2}=\pi^{-1/2}\int_0^\infty z^{-1/2}e^{-zw}\,dz$
for $w>0$. The shift $W_t\ge v_-$ and $\E|M_{T_m}|\le C\sqrt K$ (by
independence of $T_m$ and the uniform second moment) justify absolute
Fubini. Equations \eqref{eq:dag-transform} and \eqref{eq:dag-uniform-z}
then give
\begin{equation}\label{eq:dag-laplace}
 U_m=\frac{1}{\sqrt\pi}\int_0^\infty
                 z^{-1/2}e^{-zv_-} f_{m,z}'(0)\,dz.
\end{equation}
The uniform derivative estimate yields
\begin{equation}\label{eq:dag-single}
 |U_m|\le C(Km+3)^{1/3}.
\end{equation}
Together with \eqref{eq:dag-return} this proves the lemma.
\end{proof}

For comparison, the single-clock bound alone gives
\begin{equation}\label{eq:dag-resource}
 |U^{\rm det}|\le C[(Km+3)^{1/3}+\sqrt{K/m}].
\end{equation}
Choosing $m=\lceil K^{1/5}\rceil$ (eventually $m\le n$) gives order
$1+K^{2/5}$ on \eqref{eq:budget}. We will instead compare nearby
deadline scales through a shared-clock representation and sum all
increments to the exact endpoint $T_n=n$.

\subsection{A shared-clock comparison of two auxiliary deadlines}
\begin{lemma}[Linear-size shared-clock occupation estimate]\label{lem:dag-pair}
For integers $1\le d\le\ell\le n$ and the deadline marginals of
Lemma~\ref{lem:dag-single},
\begin{equation}\label{eq:dag-pair}
 |U_d-U_\ell|\le C(d^{-1/2}+\ell^{-1/2})[K(d+\ell)+3]^{1/3}.
\end{equation}
In particular, for $d\le\ell\le2d$,
\begin{equation}\label{eq:dag-pair-dyadic}
 |U_d-U_\ell|\le C K^{1/3}d^{-1/6}.
\end{equation}
The constant is uniform in the physical residence probabilities, the
integers $d,\ell,n$, and the controller of size at most $K$.
\end{lemma}
\begin{proof}
\emph{Shared thinning and the two equal-mean marginals.}
Set $c_i=v_i-v_-$, $c_*=v_+-v_-$, and
$\mathcal O_t=n^{-1}\sum_{u=1}^t c_{J_{u-1}}$, so
$W_t=v_-+\mathcal O_t$. The denominator is always the physical $n$,
not the auxiliary duration. Fix $q=\ell/n$, $a=d/\ell$, $p=d/n=qa$.
Let $(F_t)_{t\ge1}$ and $(R_t)_{t\ge1}$ be independent iid Bernoulli
streams of parameters $q$ and $a$, respectively, independent of the
entire continued physical chain under every analytic tilt. The fine
clock $T_\ell$ counts the $\ell$th success of $F_t$; the coarse clock
$T_d$ counts the $d$th success of $F_tR_t$. The product indicators
are iid Bernoulli($p$), so each deadline has exactly the marginal in
Lemma~\ref{lem:dag-single}, including the common mean $n$. Both are
stopping times in $\sigma(F_s,R_s:1\le s\le t)$. They are generally
dependent, but each is independent of the physical trajectory.

At the start of trial $t$, put
\[
 I_+(t)=\ind_{\{T_d<t\le T_\ell\}},\qquad
 I_-(t)=\ind_{\{T_\ell<t\le T_d\}},\qquad w_\pm(t)=\E I_\pm(t).
\]
Completion on trial $t$ is counted as completion before trial $t+1$,
not before trial $t$. Equal means and the single-clock variance
formulas, without any assumption of independent deadlines, give
\begin{equation}\label{eq:dag-clock-mass}
 \begin{gathered}
 h_+:=\E(T_\ell-T_d)_+=\E(T_d-T_\ell)_+=:h_-=h,\\
 2h=\E|T_\ell-T_d|
 \le\E|T_\ell-n|+\E|T_d-n|
 \le n(d^{-1/2}+\ell^{-1/2}).
 \end{gathered}
\end{equation}
Thus the signed expected interval has zero total mass; equality is
asserted only at the initial law, not at intermediate clock states,
individual times, or physical states.

Put $k_i=e^{-zc_i/n}$ and $\Xi_t=e^{-z\mathcal O_t}$, with $\Xi_0=1$.
The inclusive telescoping identity on the \emph{actual coupled clocks}
is
\begin{equation}\label{eq:dag-clock-telescope}
 \Xi_{T_d}-\Xi_{T_\ell}
 =\sum_{t\ge1}\big(I_+(t)-I_-(t)\big)
              \Xi_{t-1}(1-k_{J_{t-1}}).
\end{equation}
The sum for either orientation has finite absolute expectation by
\eqref{eq:dag-clock-mass}; simultaneous completion gives an empty
interval. Since the physical path is independent of the clocks for
all $\theta$, after expectation the needed clock data are exactly
$w_+(t)$ and $w_-(t)$ at each original absolute trial $t$.

\emph{Compressed clock and one-time reward equivalence.}
Construct a separate homogeneous reward chain $C$ with live vertices
$F_j$ for $0\le j<\ell$ (fast successes so far), $S_r$ for
$1\le r\le d$ (remaining coarse successes), and a dead vertex
$\partial$. These state names do not denote the Bernoulli coins.
Start at $F_0$. In $F_j$ use a Bernoulli($q$) coin: failure self-loops,
success advances to $F_{j+1}$ if $j+1<\ell$. On the last fast success,
sample a branch into $S_r$ with conditional probability
\[
 \binom{\ell}{d-r}a^{d-r}(1-a)^{\ell-d+r},\qquad 1\le r\le d,
\]
and into $\partial$ with the remaining probability. This is a fixed
transition table, the binomial($\ell,a$) mass at $d-r$; no binomial
count is kept beyond the selected next state. At $S_r$ use a
Bernoulli($p$) coin, self-looping on failure and decreasing $r$ by one
on success, with $S_1$ entering $\partial$. The dead vertex absorbs.
The total clock count is $\ell+d+1$ and the nonself graph is forward
in the order $F_0,\ldots,F_{\ell-1},S_d,\ldots,S_1,\partial$. Write
$R$ for the transition matrix of this compressed chain and
$\omega_0=F_0$ for its initial vertex. The transition matrix is fixed
independently of the physical chain and of the tilt.

With $\operatorname{Bin}(j,a)$ denoting a binomial variable, use the
pretrial rewards
\begin{equation}\label{eq:dag-compressed-rewards}
 \begin{aligned}
 e_+(F_j)&=\Pr(\operatorname{Bin}(j,a)\ge d), & e_-(F_j)&=0,\\
 e_+(S_r)&=0, & e_-(S_r)&=1,\\
 e_+(\partial)&=0, & e_-(\partial)&=0.
 \end{aligned}
\end{equation}
For every integer $t\ge1$ the compressed graph has exactly the
oriented one-time occupation expectations
\begin{equation}\label{eq:dag-one-time}
 \E e_+(C_{t-1})=w_+(t),\qquad \E e_-(C_{t-1})=w_-(t).
\end{equation}
To prove the first identity, condition on the fast coin stream through
$t-1$. Given $j<\ell$ fast successes, their selected thinning labels
are independent Bernoulli($a$). The coarse deadline has occurred
before $t$ with probability $\Pr(\operatorname{Bin}(j,a)\ge d)$;
if the fine clock is finished the positive interval is already over.
The compressed fast states have the exact fast-prefix probabilities.
In particular,
\[
 w_+(t)=\sum_{j=0}^{\ell-1}\Pr(\operatorname{Bin}(t-1,q)=j)
                    \Pr(\operatorname{Bin}(j,a)\ge d).
\]
This proves the first equality, including the trial of fine completion.

For the second, condition on the stopped fast history through its
completion time $T_\ell=s$. The number $b$ of retained labels among
those $\ell$ successes has the binomial($\ell,a$) law independently
of the stopped fast history and $s$: conditional on those success
positions the labels are iid. By the iid stopping-time property for
the pairs $(F_t,R_t)$, the pairs after $s$ are fresh and independent
of the stopped prefix including its thinning labels. If $b<d$, the
remaining duration is the time of $d-b$ fresh Bernoulli($p$) successes;
otherwise no negative interval occurs. Conditional on $T_\ell=s$,
the binomial branch and the $S_r$ states reproduce exactly this
remaining duration. Equivalently, with impossible binomial values
assigned probability zero, the negative reward at the original trial
$t$ has the mean
\[
 \begin{aligned}
 w_-(t)={}&\sum_{s=\ell}^{t-1}\Pr(T_\ell=s)
 \sum_{b=0}^{d-1}\Pr(\operatorname{Bin}(\ell,a)=b)\\
 &\quad\times\Pr(\operatorname{Bin}(t-1-s,p)<d-b).
 \end{aligned}
\]
This equals the total compressed probability in residual states at
$t-1$ and includes the last coarse success trial. No conditioning on
future fast coins is used, and the time index is not reset in the
physical functional at entry to the residual phases.

For $d=\ell$ the two true deadlines coincide and the reachable rewards
vanish. At $\ell=n$, the fast phases advance deterministically and the
residual law remains exact. Both facts include the single-trial
boundary. Equality \eqref{eq:dag-one-time} is not a reconstruction of
the coupled history. It is sufficient because the right side of
\eqref{eq:dag-clock-telescope} is linear in the interval indicators
and the full physical trajectory is independent of the clocks at every
tilt. The clock and physical chains may therefore be sampled independently
and the expectation of that identity evaluated using the compressed
rewards, without claiming a pathwise substitution.

\emph{A negative control for multi-time preservation.}
For $n=4,d=1,\ell=2$, one has $q=a=1/2$, $p=1/4$. The original
$I_+(2)I_-(3)$ vanishes identically because only one orientation can
occur on a coupled path. However the compressed event
$C_1=F_1,C_2=S_1$ has probability $(1/2)(1/2)(1/4)=1/16$;
on it the product of rewards is $(1/2)\cdot1$. Thus
\[
 \E[I_+(2)I_-(3)]=0,\qquad
 \E[e_+(C_1)e_-(C_2)]=1/32.
\]
The latter equality follows because this is the only nonzero product
at these indices. This counterexample rules out preservation of the
full history and multi-time reward products, but not the one-time
expectations needed here.

\emph{The compensated killed-score martingale.}
Let $\mathcal F_t$ be the physical state filtration at $\theta=0$.
The factor $\Xi_t=\Xi_{t-1} k_{J_{t-1}}$ is
$\mathcal F_{t-1}$-measurable. By \eqref{eq:mean-mart},
\[
 \E_P[M_t\Xi_t\mid\mathcal F_{t-1}]
     =M_{t-1}\Xi_{t-1}k_{J_{t-1}}.
\]
Consequently $M_t\Xi_t$ is not generally a martingale. Its compensated
process
\begin{equation}\label{eq:dag-killed-mart}
 M_t\Xi_t+\sum_{u=1}^t
       M_{u-1}\Xi_{u-1}(1-k_{J_{u-1}})
\end{equation}
is a martingale. In particular, if $F_z(t)=\E_P[M_t\Xi_t]$, then
\begin{equation}\label{eq:dag-killed-diff}
 F_z(t-1)-F_z(t)=\E_P[M_{t-1}\Xi_{t-1}(1-k_{J_{t-1}})].
\end{equation}
This also checks the boundary score in \eqref{eq:dag-clock-telescope}:
trial $t$ contributes its occupation factor, but its predictable
mark reward needs only the score through $t-1$. The next centered
increment has zero conditional expectation. All these expected terms
are integrable by the uniform second-moment bound and the finite
expected interval lengths. Equivalently we can differentiate the exact
probability identity below for every admissible tilt, avoiding any
formal differentiation of a pathwise infinite sum.

\emph{Normalize the interval law by its remaining occupation.}
Fix either orientation $e=e_+$ or $e=e_-$ separately. Define the clock
potential
\[
 h_e(\omega)=\E_\omega\sum_{t\ge1} e(C_{t-1}),\qquad
 h_{e,0}=h_e(\omega_0).
\]
From every live clock state the expected time before the dead vertex
is at most $\ell/q+d/p=2n$, so the potential is finite. It is zero if
no further positive reward is possible, and in particular at the dead
vertex. Conditioning on the first clock step gives
\begin{equation}\label{eq:dag-clock-potential}
 h_e(\omega)=e(\omega)+\sum_{\omega'}R_{\omega\omega'}h_e(\omega').
\end{equation}
The initial potential $h_{e,0}$ equals the corresponding orientation
mass in \eqref{eq:dag-clock-mass} by \eqref{eq:dag-one-time}. If it
is zero, both oriented expectations vanish for every tilt. Otherwise restrict to clock states
with positive potential and use the following exact reward-normalized
$h$-transform: at state $\omega$, mark the current trial with probability
$e(\omega)/h_e(\omega)$, or continue to $\omega'$ with probability
\begin{equation}\label{eq:dag-h-transform}
 \widehat R_{\omega\omega'}=
       R_{\omega\omega'}\frac{h_e(\omega')}{h_e(\omega)}.
\end{equation}
The probabilities are nonnegative and their sum, including marking,
is one by \eqref{eq:dag-clock-potential}. This argument applies to
fractional rewards as well as indicators; no rounding of the rewards
is used. Transitions to zero-potential
states have zero weight. The self-loop continuation probability is
exactly $R_{\omega\omega}<1$, since each live vertex is either a
fast phase with success probability $q>0$ or a residual phase with
success probability $p>0$. All continuing nonself moves advance in
the displayed clock order. Neither the potential nor this clock law
depends on the physical chain, $\theta$, or $z$.

For a word $\omega_0,\ldots,\omega_{t-1}$ followed by a mark at trial $t$,
the product of potential ratios telescopes to
\begin{equation}\label{eq:dag-mark-law}
 \Pr_{\rm mark}(\omega_0,\ldots,\omega_{t-1},\text{mark at }t)
 =\frac{e(\omega_{t-1})}{h_{e,0}}
        \prod_{u=1}^{t-1}R_{\omega_{u-1}\omega_u}.
\end{equation}
Summing over all words and $t$ yields total mass one by the definition
of $h_{e,0}$; marking occurs almost surely. Its time marginal is
$w_\pm(t)/h$ by \eqref{eq:dag-one-time}. This is a normalized reward
occupation law, not uniform sampling from an interval with its
original, unweighted distribution. For every nonnegative physical prefix
functional $Z_t$ independent of the clocks (and for bounded signed
functionals), the independence and \eqref{eq:dag-mark-law} imply
\begin{equation}\label{eq:dag-mark-expectation}
 \E_{{\rm mark},\theta} Z_{\text{mark trial}}
 =\frac{1}{h_{e,0}}\sum_{t\ge1}
       \E[e(C_{t-1})]\E_\theta Z_t .
\end{equation}
The index $t$ here is the trial of the mark, not the trial after it.

\emph{Realization as a bounded terminal probability.}
The transform difference is zero if $z=0$ or $c_*=0$. Otherwise set
$a_z=zc_*/n>0$ and $r_z(i)=(1-k_i)/a_z\in[0,1]$, using
$1-e^{-x}\le x$ for $x\ge0$. Define, for each orientation,
\begin{equation}\label{eq:dag-mark-reward}
 G_{e,z}(\theta)=\E_{{\rm mark},\theta}
                        [\Xi_{t-1}r_z(J_{t-1})],
\end{equation}
where $t$ is the mark trial. Equations \eqref{eq:dag-clock-telescope},
\eqref{eq:dag-one-time}, and \eqref{eq:dag-mark-expectation}, with the
equal initial masses
\eqref{eq:dag-clock-mass}, give the exact signed identity
\begin{equation}\label{eq:dag-pair-transform}
 f_{d,z}(\theta)-f_{\ell,z}(\theta)
       =a_z h\,[G_{+,z}(\theta)-G_{-,z}(\theta)].
\end{equation}
When $h=0$ the left side is zero, so no normalized graph is needed.
In the nonzero case a constant common to the two normalized rewards
cancels. The quantitative improvement uses the small interval mass
outside the derivative bound, not an assumed second derivative in time.

For either orientation construct a homogeneous auxiliary graph with
vertices $(i,\omega)$ for physical state $i$ and positive-potential
clock state $\omega$, and two terminal labels (success and failure).
Initialize with the original physical initial law and $\omega_0$.
At $(i,\omega)$ draw the mark or continuation choice from the transform
\eqref{eq:dag-h-transform} (including the mark probability). On marking,
enter success with probability $r_z(i)$ and failure otherwise. On a
continuation to $\omega'$, survive with probability $k_i$, or enter
failure if not; on survival draw the physical transition
$p_{ij}(\theta)$ and go to $(j,\omega')$. This implements precisely
\eqref{eq:dag-mark-reward}: survival through trial $t-1$ is accounted
for, and the factor $1-k_i$ of the mark trial is represented in the
normalized mark reward. No additional physical transition is needed
on marking. Identity \eqref{eq:dag-pair-transform} holds for all
admissible $\theta$ and thus can be differentiated; the compensation
\eqref{eq:dag-killed-mart} also verifies that no last score contribution
has been lost. The two orientations need not share a mark distribution.

The full declared size of either auxiliary graph is at most
\begin{equation}\label{eq:dag-pair-size}
 S\le K(d+\ell)+2.
\end{equation}
This counts every physical--clock pair among the $\ell$ fast and $d$
residual phases and both terminal labels. The dead clock vertex has
zero potential and is excluded. The last fast success samples the
fixed binomial branch directly; there is no saved thinning history,
age, or additional phase. There is no extra mark flag, because a
mark terminates immediately. Nonself moves advance the physical
topological order or the compressed clock order, or terminate. A live self-loop has probability
$k_i p_{ii}(\theta)R_{\omega\omega}<1$. Hence every live vertex has
positive departure probability, even when the physical state has no
exit, or a clock is deterministic. All positive transition terms are
parameter-independent or nonnegative weighted sums of the physical
probabilities $p_{ij}(\theta)$ with fixed coefficients. Their relative
derivatives at zero are bounded by $B_\star$, with fixed support near
zero; there is no derivative of the clock potential. The potentially
small exit probability introduces no divergence: summing geometric
self-loops exactly as in the single-clock proof leaves the terminal
probability unchanged, and its normalized exit derivatives are
bounded by $2B_\star$. The resulting graph is strictly acyclic and
all paths terminate. Lemma~\ref{lem:dag-sensitivity} therefore gives
\begin{equation}\label{eq:dag-mark-sensitivity}
 |G'_{e,z}(0)|\le C B_\star[K(d+\ell)+3]^{1/3}
\end{equation}
uniformly in $z$, the original holding probabilities and $n,d,\ell$.
All the auxiliary vertices are charged for this bound. They are proof
vertices only, not persistent memory of the physical controller.

Combining \eqref{eq:dag-clock-mass}, \eqref{eq:dag-pair-transform}, and
\eqref{eq:dag-mark-sensitivity} yields
\begin{align}
 |f'_{d,z}(0)-f'_{\ell,z}(0)|
 &\le C B_\star c_* z(d^{-1/2}+\ell^{-1/2})\notag\\
 &\hspace{20mm}\times[K(d+\ell)+3]^{1/3}.
 \label{eq:dag-pair-z}
\end{align}
The factor $z$ is integrable against $z^{-1/2}e^{-zv_-}$, because
$v_->0$. Subtract the two individually absolutely convergent Laplace
integrals \eqref{eq:dag-laplace}, integrate \eqref{eq:dag-pair-z} and
use $\int_0^\infty z^{1/2}e^{-zv_-}\,dz=\Gamma(3/2)v_-^{-3/2}$.
This proves \eqref{eq:dag-pair} without any $z$ truncation, lost physical
paths, or controller-dependent constant. For $d\le\ell\le2d$ the
vertex factor is $O(K^{1/3}d^{1/3})$ while the interval factor is
$O(d^{-1/2})$, proving \eqref{eq:dag-pair-dyadic}.
\end{proof}

\subsection{Dyadic comparison to the exact deterministic horizon}
\begin{proposition}[Fixed-horizon signed resource inequality]\label{prop:dag-resource}
For the above physical controller, all integers $1\le m\le n$ satisfy
\begin{equation}\label{eq:dag-improved-return}
 |U^{\rm det}-U_m|\le C K^{1/3}m^{-1/6}.
\end{equation}
In particular,
\begin{equation}\label{eq:dag-correlation}
 \left|\E_P[M_n(V_n^0/n)^{-1/2}]\right|\le C K^{1/3}.
\end{equation}
\end{proposition}
\begin{proof}
Use the finite sequence $m,2m,4m,\ldots$ up to the last term not
exceeding $n$, followed by $n$ if it is not already a term. Every
adjacent pair satisfies $d\le\ell\le2d$. By
\eqref{eq:dag-pair-dyadic},
\begin{equation}\label{eq:dag-dyadic-sum}
 |U_n-U_m|\le C K^{1/3}m^{-1/6}\sum_{j\ge0}2^{-j/6}
 \le C' K^{1/3}m^{-1/6}.
\end{equation}
The final pair is counted at its actual lower dyadic scale. For $m=n$
there are no increments. No common coupling of all scales is required:
each pair estimates the difference of the same two marginal-defined
quantities, and the different pairs may use different shared clocks.
Since $T_n=n$ almost surely, $U_n=U^{\rm det}$ exactly. There is no
residual error from approximating deterministic time. At $m=1$,
\eqref{eq:dag-single} gives $|U_1|\le CK^{1/3}$; combining with
\eqref{eq:dag-dyadic-sum} proves \eqref{eq:dag-correlation}, including
$n=1$. The largest auxiliary pair graph may have order $Kn$ vertices;
the small interval factor in \eqref{eq:dag-pair} is retained before
summing. The graphs are separately used to prove scalar inequalities,
not concatenated into a physical machine. No free clock, elapsed-time
register, or mark is supplied to the actual controller or detector.
This is a vertex-count argument, not a bound on the bit complexity of
probability tables or entropy of full auxiliary histories. Every
actual path at deterministic $n$, including those still in transient
states, is included. The proof never replaces $n$ by eventual physical
absorption.
\end{proof}

\subsection{The improved ceiling for the actual fixed-horizon test}
\begin{proof}[Proof of Theorem~\ref{thm:dag-upper}]
Retain the conditional path mean $M_n$ in the proof of the normal
mixture in Section~\ref{sec:leakproof}. With
$F_n(x)=P(L_n\le nD_*+x)$, equations \eqref{eq:BE},
\eqref{eq:bad-paths}, and \eqref{eq:variance-derivative} show
\begin{equation}\label{eq:dag-mean-mixture}
 F_n(x)=\E_P\Phi((x-M_n)/\sqrt{V_n^0})
             +O(n^{-1/2}+K/n),
\end{equation}
uniformly in real $x$. Indeed on $V_n\ge nv_-/2$ the conditional third
absolute central moments sum to at most $2B_\star V_n$; Berry--Esseen
costs $O(n^{-1/2})$ there. Replacing $V_n$ by $V_n^0$ while holding
the conditional mean fixed costs at most $C|V_n-V_n^0|/n$ by the
uniform variance derivative. On the complement bound the CDF difference
by one, and use \eqref{eq:variance-split} and \eqref{eq:dag-leakage}
to bound both averaged errors by $O(n^{-1/2}+K/n)$. The same estimate
holds for the strict CDF by continuity of the normal mixture. All actual
paths at time $n$ are included, with no physical absorption assumption.

The normal CDF has globally bounded second derivative, so
$|\Phi(u)-1/2-\varphi(0)u|\le C u^2$ for all real $u$.
Apply this at $(x-M_n)/\sqrt{V_n^0}$ and $x/\sqrt{V_n^0}$, subtract,
and use $V_n^0\ge nv_-$ and $\E_P M_n^2\le2B_\star^2(K-1)$.
Writing $\mathcal H_n(x)=\E_P\Phi(x/\sqrt{V_n^0})$ as before gives
\begin{align}
 \E_P\Phi((x-M_n)/\sqrt{V_n^0})-\mathcal H_n(x)
  &=-\frac{\varphi(0)}{\sqrt n}\E_P[M_n g(W_n)]
       +O((x^2+K)/n).\label{eq:dag-taylor}
\end{align}
The signed correlation is essential: no independence of the mean and
variance or reduction of the raw leakage to $o(K)$ is asserted.
By Proposition~\ref{prop:dag-resource},
\begin{equation}\label{eq:dag-cdf-bound}
 F_n(x)\ge\mathcal H_n(x)-C_0 r_K/\sqrt n
               -C_1\big[n^{-1/2}+(x^2+K)/n\big],\qquad
 r_K=1+K^{1/3}.
\end{equation}
In the window \eqref{eq:dag-window}, $\delta=O(K^{1/3})$, and
$\mathcal H_n(\delta)\ge\alpha_n$ by the same pointwise extremal
variance argument used in \eqref{eq:mixture-slope}. For fixed $H>0$
put $x=\delta+Hr_K$. Then $x^2=O_H(K)$, and $(x^2+K)/n=o(n^{-1/2})$
under \eqref{eq:budget}. All standardized arguments between $\delta$
and $x$ lie in $[-1,1]$ eventually, uniformly in the controller. Hence
\[
 \mathcal H_n(\delta+Hr_K)\ge\alpha_n+dHr_K/\sqrt n,
 \qquad d=\varphi(1)/\sqrt{v_+}>0.
\]
The constants $C_0,C_1$ in \eqref{eq:dag-cdf-bound} are independent
of $H$. Choose $H$ fixed sufficiently large, and only then take $n$
large enough that the Taylor remainder divided by $n^{-1/2}$ is bounded.
Equations \eqref{eq:dag-cdf-bound} and the slope bound imply
\[
 P(L_n\le t_{0,n}+Hr_K)\ge\alpha_n+r_K/\sqrt n.
\]
This is the actual likelihood CDF at a deterministic threshold. Apply
the exact acceptance-mass inequality \eqref{eq:mass}, valid for every
feasible test including randomized ties, to obtain
\[
 \beta_{\mathsf C}^*(n,\alpha_n)
 \ge r_K n^{-1/2}\exp(-t_{0,n}-Hr_K).
\]
The reference is not being identified with the exact NP cutoff. The
controller-side lower bound uses the accepted mass below this threshold.
It does not require a uniform $O(n^{-1/2})$ unit-shell upper bound for
an arbitrary DAG controller.
Corollary~\ref{cor:comparator-envelope} gives the two-sided comparator
bounds, since $\alpha_n\to1/2$. Its upper bound comes from the actual
fixed-action half-open unit shells \eqref{eq:fixed-shells}, and its lower
bound uses the single common threshold of Proposition~\ref{prop:OL}
for every deterministic schedule before averaging over a common-law
public seed. In particular the global level, not a level per seed, is
used. With \eqref{eq:classes}, the two $n^{-1/2}$ factors are retained
before taking the ratio:
\[
 \log\frac{\beta_{\OL}^*}{\beta_{\mathsf C}^*}
 \le\log\frac{\beta_{\const}^*}{\beta_{\mathsf C}^*}
 \le Hr_K+\log C_{\rm fix}-\log r_K .
\]
This proves the theorem on the stated window. The larger compact-level
DAG bound remains valid by Corollary~\ref{cor:dag}; the Taylor argument
here is not used to extend the sharper ceiling outside its stated regime.
\end{proof}

\subsection{Acyclic achievability with every layer charged}
\begin{proof}[Proof of Theorem~\ref{thm:dag-lower}]
Use the branch choices \eqref{eq:branches} and the same bit kernel
\eqref{eq:bit}. Suppress $n$ in the design. For $K\ge8$, put
\[
 w=\lfloor(K/8)^{1/3}\rfloor,\qquad H=4w^2.
\]
Declare all transient pairs $(u,j)$ with $0\le u<H$, $-w<j<w$,
where both coordinates are integers, and two absorbing labels $B,O$
using $b,o$ respectively. Start at $(0,0)$. The full declared count,
including even unreachable parity pairs, is
\[
 H(2w-1)+2=8w^3-4w^2+2\le8w^3\le K.
\]
For $K<8$ use just the absorbing baseline label. Eventually
$K^{1/3}/4\le w\le K^{1/3}/2$ and $w\to\infty$.

Every transient state uses $b$. After the observation draw the fresh
bit $\epsilon$ with \eqref{eq:bit} and set $j'=j+\epsilon$. In the
following priority order, route to
\[
 \begin{cases}
 O,& j'=sw,\\
 B,& j'=-sw\ \text{or}\ u+1=H,\\
 (u+1,j'),&\text{otherwise}.
 \end{cases}
\]
The favorable hit takes priority even on the deadline observation.
A hit after observation $k$ first changes the action at observation
$k+1$ (if present); the hit observation itself uses $b$. Both labels
self-loop and draw no further bits. The kernels consult only the current
state and, on updating, the current output and fresh randomness. All
layer information is charged to the declared vertices. Transient edges
increase $u$ or enter a sink, so the graph after deletion of self-loops
is a DAG under both hypotheses. Indeed both bit probabilities are
strictly positive for every output, and the action/update kernels and
support are common to $P,Q$. No external clock or persistent private
seed is used.

Under $P$ the interior bits are fair by \eqref{eq:conditional-bit}.
Let $\tau$ be the endpoint hitting time of the fair walk continued
until a hit; the actual word stops at $k=\tau\wedge h$ with
$h=\min(n,H)$. Its designation distinguishes favorable hit, opposite
hit and no hit through $h$. A hit at $h$ is classified as a hit, not as
censoring. If the record ends before the deadline without a hit, the
controller is still transient. If the deadline ends the word first,
the remaining observations (if any) use $b$.

For every valid word, its joint output law is exactly
\eqref{eq:prefix-joint}, with $c(\epsilon)=o$ only on a favorable hit
and $b$ otherwise: validity is a restriction solely on the bit word
and the two cutoffs. Its weight is $2^{-k}$ and its normalized law is
\eqref{eq:prefix-product}. Apply the same capped stopping functional to
the iid virtual all-baseline pairs of Section~\ref{sec:hom}. The word
weights and prefix factors agree; summing out unused virtual bits leaves
an independent $P_b$ suffix. Opposite hits and all censored words have
identical true conditional score laws. On favorable words both means
are $nD_*+s\gamma_bw$ by \eqref{eq:conditional-mean}. The two strictly
positive bit-conditioned variances and the positive endpoint variances
bound the total conditional variances between $cn$ and $Cn$ for all
words, including those without a suffix. The $n$ independent, possibly
nonidentical summands have uniformly bounded centered third moments.
Thus \eqref{eq:BE}--\eqref{eq:interval} apply to both laws uniformly.

Bounded stopping and reflection give \eqref{eq:ruin}; in particular
$\E\tau=w^2$ follows from bounded stopping of the squared walk minus time,
monotone convergence for time and dominated convergence for the squared
position. Therefore
\[
 P(J_\tau=sw,\ \tau\le H)\ge\tfrac12-w^2/H=\tfrac14.
\]
Here $H\le K^{2/3}=o(n)$, so eventually $H\le n/2$. This event is then
an actual favorable hit before or at the deadline, with at least $n/2$
observations remaining. No eventual hit after the deadline is counted.

With $C_\Phi,\gamma_{\min}$ as in Section~\ref{sec:hom}, choose
$0<a_{\rm d}\le\gamma_{\min}/(16C_\Phi\sqrt{v_+})$.
Then \eqref{eq:dag-window} and $K^{1/3}\le4w$ imply
$|\delta|\le\gamma_bw/4$ eventually. At a favorable word the centered
reference argument is $x=\delta-s\gamma_bw$ and the conditional
variances are $V_c=V_{\rm pre}+(n-k)v_c$, $c=b,o$.
Below the median $x\ge3\gamma_bw/4>0$ and $V_o\ge V_b$; at or above
it $x\le-3\gamma_bw/4<0$ and $V_o\le V_b$. Hence the conditional
normal difference $\Phi(x/\sqrt{V_b})-\Phi(x/\sqrt{V_o})$ is
nonnegative, by the derivative in \eqref{eq:derivative}. It is zero
at a horizon hit. On the event of probability at least $1/4$ above,
$|V_b-V_o|\ge n(v_+-v_-)/2$. Since $|x|\asymp w=o(\sqrt n)$ and
$V_c\asymp n$, that derivative gives a difference at least
$c_1 w/\sqrt n$ with fixed $c_1>0$. All later favorable words have the
same weak normal sign; all other words have equal true conditional
laws. Averaging over the complete common partition and subtracting
at most $2B/\sqrt n$ for the two Berry--Esseen errors proves
\[
 P_b(L_n<t_0)-P_{\mathsf C_{\rm d,n}}(L_n<t_0)
 \ge c_1w/(4\sqrt n)-2B/\sqrt n.
\]
In particular, censoring is not treated as a discarded error event.
The iid baseline strict CDF is $\alpha_n+O(n^{-1/2})$. As $w\to\infty$,
the controller has a strict CDF margin $d w/\sqrt n$, $d>0$, and its
averaged closed-interval bound is $C(\ell+1)/\sqrt n$ for length $\ell$.
Remark~\ref{rem:quantile} also locates the exact baseline cutoff within
$O(1)$ of $t_0$, preserving the signed distances from the favorable
conditional means.

Apply Lemma~\ref{lem:transfer} with the diverging scale $w$ in place
of $K_n$ (the lemma's proof uses only the margin and divergence of that
scale). In particular, a fixed shift $\vartheta w$, with
$0<\vartheta<d/(2C)$, gives a feasible test accepting every threshold
tie. Its true likelihood unit-shell bound is
$C'n^{-1/2}e^{-t_0-\vartheta w}$; the exact NP optimum is no larger.
This proves \eqref{eq:dag-lower-beta} since $w\ge K^{1/3}/4$.
Proposition~\ref{prop:OL} and Corollary~\ref{cor:comparator-envelope}
apply at these same levels, since $\alpha_n\to1/2$. They use a single
threshold for every deterministic action vector before averaging any
public seed and allow arbitrary randomized ties under one global level.
Taking the ratio gives the claimed $\Omega(K_n^{1/3})$ gain, with both
$n^{-1/2}$ factors retained. Theorem~\ref{thm:dag-upper} supplies the
upper bound on the very same acyclic class and window, giving
\eqref{eq:dag-gap} with matching order $K_n^{1/3}$. The distinct
variance condition is essential to this lower construction; no
matching lower bound is claimed for a general fixed experiment without
that condition.
\end{proof}

\section{A moving corridor with a free deterministic clock}\label{sec:clock}

Fix $A_0<\infty$ in \eqref{eq:wide}. Reuse \eqref{eq:bit} and the
baseline choice \eqref{eq:branches}. Set fixed $r\in(0,1/2)$ and
$C_0>0$, and define
\begin{equation}\label{eq:clock-params}
 m=\lfloor C_0K^2\rfloor,\quad w=\lfloor rK\rfloor,\quad
 d_i=\left\lfloor\frac{\delta i}{\gamma_b m}\right\rfloor
 \quad(0\le i\le m).
\end{equation}
For all sufficiently large $n$, $m<n/2$ and $2w+2\le K$.

\subsection{The physical clocked controller}
Its states are $\{-w,\ldots,w\}$ and one cemetery state $\partial$,
with initial state zero. Every observation $1,\ldots,m$ uses action
$b$, including after overflow. At a non-cemetery state, after the $i$th
observation draw the bit in \eqref{eq:bit} and form
\begin{equation}\label{eq:clock-update}
 J_{i-1}+B_i-(d_i-d_{i-1}).
\end{equation}
If it lies in $[-w,w]$, it becomes $J_i$. All other updates enter
$\partial$. The cemetery state is permanent. Since
$|\delta|=O_{A_0}(K)$ and $m$ is of order $K^2$, the deterministic
center has one-step increments in $\{-1,0,1\}$ eventually. Any
overshoot is sent to the single cemetery state.

After observation $m$, freeze the surviving integer label or the
cemetery state. Let
\begin{equation}\label{eq:clock-event}
 E_n=\left\{J_m\ne\partial,\quad
       \lceil w/3\rceil\le sJ_m\le\lfloor2w/3\rfloor\right\}.
\end{equation}
For observations $m+1,\ldots,n$, choose $o$ on $E_n$ and $b$
otherwise. The frozen labels themselves determine this choice.
The deterministic clock supplies both the center increments and the
stage boundary. The clock and frozen state together determine the
post-stage action. In particular, observation
$m$ still uses $b$, and the future has length $N=n-m$.

For the proof, continue the iid pairs $(Y_i,B_i)$ to all $i\le m$
even after overflow by adding unused fresh coins. These additional bits
are proof variables. After overflow, the cemetery state and its action
are fixed by the physical controller. Such a continuation is valid because all real
first-stage actions remain $b$. With $W_i=\sum_{j\le i}B_j$, survival
means exactly $|W_i-d_i|\le w$ for all $i\le m$, and on survival
$J_m=W_m-d_m$.

\subsection{The joint path limit and a signed expectation}
For one baseline pair put $\xi=Z_b(Y)-D_*$ and
$R=\xi-\gamma_bB$. Directly from \eqref{eq:conditional-bit},
\begin{equation}\label{eq:residual}
 \E R=0,\quad \Cov(B,R)=0,\quad
 \Var(R)=v_b-\gamma_b^2>0.
\end{equation}
The final inequality follows from $b_0^2>v_b$. The bounded iid vectors
$(B_i,R_i)$ have diagonal nonsingular covariance. We use the joint
functional central limit theorem, in its usual continuous-limit form
(see Billingsley~\cite{Billingsley}). It is the limiting Brownian
coordinates whose independence is used below. Indeed the finite-dimensional limits follow by the ordinary multivariate CLT on disjoint blocks. For either interpolated coordinate the fourth moment of an increment over an interval of length $h$ is at most $Ch^2$: for $h\ge K^{-2}$ expand the fourth moment of at most $K^2h+2$ independent centered partial terms after division by $K$, and for smaller $h$ use the deterministic slope bound $CK$. This gives tightness on compact time intervals.

Let $H_n=\delta_n/K_n$. The level window bounds $|H_n|$ by a constant
depending on $A_0$ and the fixed experiment. Along any subsequence take
a further subsequence with a fixed $(b,o,s)$ and $H_n\to H$.
On the time scale $i/K^2\in[0,C_0]$, interpolate the partial sums.
The joint convergence and deterministic centering give
\begin{equation}\label{eq:FCLT}
 \left(K^{-1}\sum_{i\le\lfloor K^2t\rfloor}B_i,
       K^{-1}\sum_{i\le\lfloor K^2t\rfloor}R_i\right)
 \ \Longrightarrow\ (W_t,\sigma_R W'_t),\qquad
 \frac{d_{\lfloor K^2t\rfloor}}K\longrightarrow
       \frac{H}{\gamma_bC_0}t,
\end{equation}
where $W,W'$ are independent standard Brownian motions and
$\sigma_R^2=v_b-\gamma_b^2$. Rounding errors are $O(K^{-1})$ after
scaling, and $m/K^2\to C_0$. Write
\[
 U_t=W_t-\frac{H}{\gamma_bC_0}t,\qquad
 I_+=[r/3,2r/3],\quad I_-=[-2r/3,-r/3].
\]
The limiting event corresponding to \eqref{eq:clock-event} is
\begin{equation}\label{eq:tube}
 E_H=\{\sup_{0\le t\le C_0}|U_t|<r,\quad U_{C_0}\in I_s\}.
\end{equation}
This is a continuity event. Brownian motion with a constant drift has
no atom in its one-sided running maximum at a positive level, nor in its
one-sided minimum at a negative level, and its endpoint has a density.
These facts make both the corridor boundary and the strip endpoints
null events. The discrete weak corridor and rounded strip therefore
have the same limit.

For every finite drift, $P(E_H)>0$: a narrow uniform tube about a
continuous linear path from zero to the interior of the signed strip
lies in the event and has positive Brownian probability. This elementary
support property follows equally from independent Gaussian increments
and Brownian bridges. The same boundary-null property gives continuity
of $H\mapsto P(E_H)$ by dominated convergence under deterministic
uniform path shifts. Compactness of the allowed $H$ interval, and the
finite choices of $b,s$, therefore yield a fixed $p_*>0$ such that
\begin{equation}\label{eq:uniform-tube}
 P(E_H)\ge p_*.
\end{equation}
It may become small when $A_0$ grows, but is positive for every fixed
finite $A_0$. The median and approaches to it from either side are
included.

Let $S_m=\sum_{i=1}^m(Z_b(Y_i)-D_*)$ be the actual centered score in
the first stage, and define
\begin{equation}\label{eq:G}
 G_n=\E_P[\ind_{E_n}s(S_m-\delta_n)].
\end{equation}
Since every first-stage action is $b$,
\begin{equation}\label{eq:UI}
 \E_P(S_m^2)=mv_b,\qquad
 \E_P[(S_m/K-H_n)^2]\le2mv_b/K^2+2H_n^2\le C.
\end{equation}
Thus the event-weighted scaled variables in \eqref{eq:G} are uniformly
integrable. Joint path convergence, the continuity event, and uniform
integrability imply along the extracted subsequence
\begin{align}
 \frac{G_n}{K_n}
 &\longrightarrow
 \E[\ind_{E_H}s(\gamma_b W_{C_0}+\sigma_R W'_{C_0}-H)]\notag\\
 &=\gamma_b\E[\ind_{E_H}sU_{C_0}]
 \ge\gamma_b r p_*/3>0.\label{eq:signed-limit}
\end{align}
Here the residual expectation is zero because $E_H$ depends only on
$W$ and $W'$ is independent and centered. A subsequence contradiction,
using the uniform compact-drift lower bound, proves that eventually
\begin{equation}\label{eq:signed-finite}
 G_n\ge c_3K_n
\end{equation}
for a fixed $c_3>0$. No convergence rate in the functional limit and no
central limit theorem at a random stopping time is required.

\subsection{The actual CDF gain after averaging}
Condition on the complete first-stage observations and coins, including
the analytical continuation of the bit sequence. This first-stage distribution is identical under the
controller and a virtual all-baseline continuation. Conditional on it,
the future consists of $N=n-m\ge n/2$ iid observations from $o$ on
$E_n$ and from $b$ otherwise. Under the virtual continuation all use
$b$. In the two experiments the first-stage realized score is the same.

On $E_n$ put $x=\delta_n-S_m$ and
$d_v=v_-^{-1/2}-v_+^{-1/2}>0$. The difference of the conditional normal
CDFs is
\[
 \Phi\left(\frac{x}{\sqrt{Nv_b}}\right)
 -\Phi\left(\frac{x}{\sqrt{Nv_o}}\right).
\]
For all real $u$, $\Phi(u)=1/2+\varphi(0)u+r(u)$ with
$|r(u)|\le C u^2$. A Taylor bound near zero and a linear bound outside
a compact interval establish this global form. Since
$v_b^{-1/2}-v_o^{-1/2}=-s d_v$, averaging the linear term yields
\begin{equation}\label{eq:clock-linear}
 \frac{\varphi(0)d_v}{\sqrt N}
        \E[\ind_{E_n}s(S_m-\delta_n)]
 \ge c_4K_n/\sqrt n.
\end{equation}
By \eqref{eq:UI}, the absolute averaged remainder is at most
\begin{equation}\label{eq:clock-remainder}
 C\E[(S_m-\delta_n)^2]/n=O(K_n^2/n)=o(K_n/\sqrt n).
\end{equation}
The conditional future Berry--Esseen errors in the two experiments are
each $O(n^{-1/2})=o(K_n/\sqrt n)$. Off $E_n$ the laws agree exactly.
Thus the averaged actual CDF difference is at least $c_5K_n/\sqrt n$
eventually. The signed expectation in \eqref{eq:G} controls the
comparison after averaging over first-stage records.

The virtual sum is the iid all-baseline sum, with strict CDF
$\alpha_n+O(n^{-1/2})$ at $t_{0,n}$. We obtain
\[
 P_{\clk}(L_n<t_{0,n})\le\alpha_n-d_{\clk}K_n/\sqrt n.
\]
Conditional future Berry--Esseen also gives
$\sup_xP(L_n\in[x,x+\ell]\mid\F_m)\le C(\ell+1)/\sqrt n$
uniformly over all first-stage records, including overflow. Average
this estimate and apply Lemma~\ref{lem:transfer} to prove
\eqref{eq:clk-upper}. Proposition~\ref{prop:OL} completes
Theorem~\ref{thm:clk}. Taking the ratio of the explicit upper and lower
bounds proves Corollary~\ref{cor:gain}.

\section{Matching with the identical absorption resource}
\label{sec:matching}

We verify the prescribed moment constant $C_\tau$ for the actual
homogeneous walk of Section~\ref{sec:hom}.

\begin{lemma}[A uniform tail for the actual absorbing walk]
\label{lem:walk-moment}
For the symmetric walk on $\{-w,\ldots,w\}$, absorbed at either endpoint,
started at any interior $x$,
\begin{equation}\label{eq:walk-mean-all}
 \E_x\tau=w^2-x^2\le w^2.
\end{equation}
Starting at zero,
\begin{equation}\label{eq:walk-tail}
 P_0(\tau>2qw^2)\le2^{-q}\quad(q=0,1,\ldots),\qquad
 \E_0\tau^{3/2}\le24^{3/4}w^3.
\end{equation}
\end{lemma}
\begin{proof}
For bounded $t\wedge\tau$, the square martingale gives
$\E_xJ_{t\wedge\tau}^2=x^2+\E_x(t\wedge\tau)\le w^2$.
Monotone convergence implies $\E_x\tau\le w^2-x^2<\infty$, so
absorption is almost sure. Dominated convergence for the bounded
squared state, now equal to $w^2$ at absorption, gives
\eqref{eq:walk-mean-all}. Thus
$\sup_{|x|<w}P_x(\tau>2w^2)\le1/2$.
The Markov property at successive deterministic blocks of $2w^2$
steps proves the tail inequality in \eqref{eq:walk-tail}.

If $G$ is geometric with $P(G=r)=2^{-r}$ for $r\ge1$, these block
bounds imply that $\tau$ is stochastically dominated by $2w^2G$.
Since $\E G^2=6$,
$\E\tau^2\le24w^4$ and
$\E\tau^{3/2}\le(\E\tau^2)^{3/4}\le24^{3/4}w^3$.
This second-moment calculation is specific to the walk.
\end{proof}

To prove Corollary~\ref{cor:matching}, put
\begin{equation}\label{eq:resource-scaling}
 C_*=\frac{24^{3/4}}8,\qquad
 \lambda_\tau=\min\{1,(C_\tau/C_*)^{1/3}\},\qquad
 k_n=\lfloor\lambda_\tau K_n\rfloor .
\end{equation}
Use the homogeneous construction with effective cap $k_n$ and
$w_n=\lfloor(k_n-1)/2\rfloor$. The actual, untruncated absorption
time obeys
\[
 \E_P\tau^{3/2}\le C_*k_n^3\le C_\tau K_n^3.
\]
Its $2w_n+1$ states include both absorbing endpoints and are at most
$k_n\le K_n$. At each endpoint the selected action is fixed forever.
The state index and the fixed kernels determine the policy, so the
scaled walk belongs to
$\mathfrak F_n(K_n,C_\tau)$.

Because $k_n\to\infty$, $k_n=o(\sqrt n)$, and
$k_n\ge\lambda_\tau K_n/2$ eventually, the fixed positive choice
\begin{equation}\label{eq:matching-window}
 a_{C_\tau}=a_0\lambda_\tau/2
\end{equation}
ensures that
$|\alpha_n-1/2|\le a_{C_\tau}K_n/\sqrt n$ implies
$|\alpha_n-1/2|\le a_0k_n/\sqrt n$. Theorem~\ref{thm:hom},
applied at the \emph{same} $n$ and $\alpha_n$, and
Proposition~\ref{prop:OL} give
\begin{equation}\label{eq:matching-lower}
 \log\frac{\beta_{\OL}^*(n,\alpha_n)}
               {\beta_{\mathsf C_{\homog,n}}^*(n,\alpha_n)}
 \ge \frac{\theta_{\homog}\lambda_\tau}{2}K_n
       -\log(C_{\homog}/c_0).
\end{equation}
The common-threshold bound of Section~\ref{sec:comparator} supplies
the open-loop error lower envelope used in this comparison.

For clarity, the fast-controller \emph{upper and lower} comparisons
both use the identical state cap $K_n$ and moment constant $C_\tau$.
The open-loop reference remains the unrestricted observation-independent
public schedule class defined in Section~\ref{sec:model}. No finite-state,
clock, or absorption restriction is added to that reference. Its global
type-I constraint, horizon, and full-record detector are unchanged.
The direction \eqref{eq:classes} transfers the ceiling from fixed
actions to this stronger comparator, whereas
\eqref{eq:matching-lower} supplies the separately needed lower gain.

Taking the supremum of gain over the fast class and using
Theorem~\ref{thm:fast-upper} proves Corollary~\ref{cor:matching}.
The resulting matching order applies on the fixed small window. The
upper bound for the same class holds on every fixed window in
\eqref{eq:wide}.

\section{Related work and scope}\label{sec:literature}

Hayashi~\cite[Theorem 1 and Corollary 1]{Hayashi} identifies the
first-order Stein exponent in adaptive fixed-length classical channel
discrimination as the maximum input-wise relative entropy.
Salek, Hayashi, and Winter~\cite[Theorem 2]{SHW} equate the adaptive and
product-strategy asymptotic generalized Chernoff and Hoeffding
tradeoffs for classical--quantum channels in their stated strategy
classes, which include classical discrimination. Nitinawarat, Atia,
and Veeravalli~\cite[Proposition 1 and Remark 2]{NAV} show that a
stationary pure open-loop control attains the optimal asymptotic
maximal-error exponent in binary fixed-sample controlled sensing.
The present comparison concerns finite horizons at the same type-I
level. It gives one remainder in terms of transition score leakage
and a different ceiling in terms of the number of states.

Cover~\cite{Cover} studies time-dependent updates to a finite
statistic. Cover and Hellman~\cite{CH} study time-invariant finite-memory
control for a two-armed bandit under a long-run allocation objective.
Flower and Hellman~\cite{Flower} study finite-time testing with
a decision from the final state. Berg, Shayevitz, and
Ordentlich~\cite{Berg} study deterministic homogeneous finite-memory
decision rules for iid Bernoulli observations. The width in the
read-once branching programs of Braverman, Garg, and
Zamir~\cite[Definitions 3.1--3.2]{BGZ} counts states per layer,
with a terminal decision and explicit access to time. Their skip-forward
size analysis and split/merge method~\cite[Section 5.1]{BGZ} instead
charge total vertices. Lemma~\ref{lem:dag-sensitivity} adapts that method
to bounded relative derivatives with arbitrary finite outdegree. Neither
a width bound nor a terminal coin decision gives the fixed-horizon test
bound directly. Lemma~\ref{lem:dag-pair} compresses the auxiliary
shared-clock graph by preserving the two absolute-time one-point
occupation expectations, not the complete joint history. Its
normalized reward law charges all live physical--clock vertices and
terminal labels. Proposition~\ref{prop:dag-resource} sums the
comparisons to the exact deterministic endpoint. The clocks, mark, survival weights and analytic
parameter are proof devices, not physical controller resources. Here
physical state limits apply to action selection, and the detector uses
the full record. The arbitrary-cycle state-count proof uses a separate
occupation-weighted bound at the actual endpoint of a deterministic
block. It does not assume a stationary law, positive minimal transition
probabilities, or conditional independence of the marks given the
endpoint.

Wagner, Shende, and Altu\u{g}~\cite{WSA} use feedback to select
information-density dispersion regimes in fixed-blocklength channel
coding. That is a coding-rate result, not a state-count bound for the
full-record testing problem here.

Pitman and Tang~\cite[Eq.~(1.9)]{PT} give a tree formula for eventual
first entry into a set of labels. Appendix~\ref{sec:renewal} proves
a separate finite-deadline estimate for centered transition marks and
retains the probability of each label at that deadline. The main
leakage proof uses the actual edge laws and the variance decomposition
in \eqref{eq:variance-split}.

Two different ceilings apply on compact interior type-I intervals
when cycles are allowed. The leakage ceiling depends on the actual
$B_n$ rather than on the size of the state space, and the state-count
ceiling is linear in $K$ without any bound on $B_n$ or on absorption.
With distinct maximizing variance extrema the homogeneous construction
matches the state-count order on its stated fixed small near-median
window, for each exact comparator. This is a statement about the
optimized gain, not a leading constant or a lower bound away from that
window.

For acyclic controllers the counted layer construction and shared-clock
ceiling match at order $K_n^{1/3}$ on their narrower window. The raw
$O(K)$ acyclic leakage estimate and its $O(1+\sqrt K)$ compact-level
consequence still apply outside that window. A free deterministic clock
extends the linear lower bound to any fixed multiplier of the broader
window. The fast-absorption assumption also controls the raw leakage,
and the matching comparisons within that class use the identical state
cap and prescribed absorption moment constant. These
claims use fixed full-support experiments, maximizing actions for the
feedback controller, and the exact same-horizon full-record testing
objective.

\appendix
\section{A probability-weighted score bound at a true deadline}
\label{sec:renewal}

The following auxiliary estimate uses the homogeneous joint law of
each transition and its centered mark, which may be correlated with
the next state and the duration of the excursion.

\begin{lemma}[Localized renewal with an actual deadline]
\label{lem:deadline}
Let a finite homogeneous marked Markov chain have $m_{\rm tr}$ transient
states and finitely many absorbing labels. Write $J_t$ for its state,
$\tau$ for first absorption, and $\xi_k$ for the mark of transition $k$,
including the transition producing absorption. At each reachable
transient state $i$, assume
\[
 \E_i\xi_1=0,\qquad |\xi_1|\le B_\star .
\]
Suppose absorption is almost sure from the initial state. For every
label $j$ and deterministic integer $N\ge0$,
\begin{equation}\label{eq:deadline}
 \left|\E\!\left[S_\tau\ind_{\{\tau\le N,J_\tau=j\}}\right]\right|
 \le 2B_\star m_{\rm tr}\,P(\tau\le N,J_\tau=j),
 \qquad S_\tau=\sum_{k=1}^{\tau}\xi_k .
\end{equation}
This assertion requires no absorption-time moment. If $S_\tau\in L^1$,
then also
\begin{equation}\label{eq:eventual-label}
 \left|\E[S_\tau\ind_{\{J_\tau=j\}}]\right|
 \le2B_\star m_{\rm tr}\,P(J_\tau=j).
\end{equation}
\end{lemma}
\begin{proof}
An initially absorbing state has $S_\tau=0$ and is immediate. Otherwise
fix a transient state $i$, and localize by the \emph{departure} state:
\[
 H_i(t)=\sum_{k=1}^{t\wedge\tau}
             \xi_k\ind_{\{J_{k-1}=i\}}.
\]
For a transient starting state $z$ let
\[
 F_z(t)=P_z(\tau\le t,J_\tau=j),\qquad
 g_i(z,t)=\E_z[H_i(t)\ind_{\{\tau\le t,J_\tau=j\}}].
\]
These functions vanish at $t=0$. This time-zero assertion is only for
transient starting states.

Start temporarily at $i$. Let $L\ge1$ be the first positive return to
$i$ or first absorption at any label, and write $C=J_L$ and $X=\xi_1$.
The entire $i$-localized reward of this excursion is exactly $X$.
A return transition from another state is charged at its own departure
state, and a self-loop is one excursion of length one.
Reachable states inherit almost-sure absorption, so these excursions
end almost surely. Set $F=F_i$, $G=g_i(i,\cdot)$, and
\[
 \begin{aligned}
 r_\ell&=P_i(C=i,L=\ell),&
 c_\ell&=\E_i[X\ind_{\{C=i,L=\ell\}}],\\
 a_t&=P_i(C=j,L\le t),&
 b_t&=\E_i[X\ind_{\{C=j,L\le t\}}].
 \end{aligned}
\]
Strong Markov restart with the actual remaining deadline gives
\begin{align}
 F(t)&=a_t+\sum_{\ell=1}^t r_\ell F(t-\ell),\label{eq:renewal-F}\\
 G(t)&=b_t+\sum_{\ell=1}^t c_\ell F(t-\ell)
                 +\sum_{\ell=1}^t r_\ell G(t-\ell).
                 \label{eq:renewal-G}
\end{align}
The coefficients $c_\ell$ retain the dependence of the first mark on
the excursion and its length.

Put $W_t=\ind_{\{C=i,L\le t\}}F(t-L)$. Monotonicity of $F$ yields
$0\le W_t\le F(t)$. Since $\E_iX=0$,
\begin{align}
 \left|\sum_{\ell=1}^t c_\ell F(t-\ell)\right|
 &=|\E_i[X(W_t-F(t))]|\notag\\
 &\le B_\star\bigl(F(t)-\E_iW_t\bigr)=B_\star a_t.
 \label{eq:renewal-cancel}
\end{align}
Also $|b_t|\le B_\star a_t$. Induction in the finite integer $t$,
starting with $F(0)=G(0)=0$ and using \eqref{eq:renewal-F}--%
\eqref{eq:renewal-G}, proves
\[
 |G(t)|\le2B_\star a_t+
          2B_\star\sum_{\ell=1}^t r_\ell F(t-\ell)
        =2B_\star F(t).
\]
Every return time in the induction is positive. Arbitrary longer
cycles and self-loops are included.

For the actual transient start $s$, let $T_i$ be first entrance into
$i$ and $h_k=P_s(T_i=k<\tau)$. There is no departure reward at $i$
before this entrance. Hence
\[
 g_i(s,N)=\sum_{k=0}^N h_kG(N-k)
\]
and therefore
\begin{align*}
 |g_i(s,N)|
 &\le2B_\star\sum_{k=0}^N h_kF_i(N-k)\\
 &=2B_\star P_s(\tau\le N,J_\tau=j,T_i<\tau)\\
 &\le2B_\star P_s(\tau\le N,J_\tau=j).
\end{align*}
Unreachable states contribute zero. On the event in
\eqref{eq:deadline}, every transition through absorption has one
transient departure state, so
$S_\tau=\sum_i H_i(N)$. Summing the last bounds proves
\eqref{eq:deadline}. The probability of the specified label is retained
before summation over departure states.

Finally, if $S_\tau\in L^1$, dominated convergence with dominator
$|S_\tau|$ applies to the \emph{summed} finite-deadline inequality as
$N\to\infty$. Increasing event probabilities then give
\eqref{eq:eventual-label}. No unbounded optional-stopping argument is
used in this passage.
\end{proof}

For the testing model, the actual joint mark--state kernel at state $i$
has mass $\pi(a\mid i)P_a(y)U(r\mid i,a,y)$ at mark $X_a(y)$ and next
state $r$, summed over $a,y$. Its marks are centered because every
chosen action belongs to $\M$. For the fast-absorbing class the
untruncated budget gives $\E_P\tau<\infty$, and
$|S_\tau|\le B_\star\tau$ implies integrability. For any numbers $f_j$
indexed by labels, the finite-deadline estimate also gives
\[
 \left|\E_P[S_\tau f_{J_\tau}\ind_{\{\tau\le N\}}]\right|
 \le 2B_\star m_{\rm tr}
       \sum_j |f_j|P(\tau\le N,J_\tau=j).
\]
Thus summing over labels preserves their probability weights.

\section{A distribution expansion for fast absorption}
The leakage argument gives a ceiling without identifying the linear term. Here we compute that term under \eqref{eq:budget} for the fast class \eqref{eq:fast-class}. Write $S_t=L_t-tD_*$, $\sigma_\pm=\sqrt{v_\pm}$, and let $\F_t$ contain the entire controller history through observation and update $t$. Use $m_{\rm tr}$ for the number of transient states reachable from the start. The mark at a transient departure is the centered likelihood increment, of conditional mean zero since only maximizing actions are used. Its joint law with the destination is homogeneous, so Lemma~\ref{lem:deadline} applies. The budget implies $\E\tau<\infty$ and $|S_\tau|\le B_\star\tau$.
For each absorbing label $j$, let $a(j)\in\M$ be its permanent action,
$\sigma_j=\sqrt{v_{a(j)}}$, and define
\begin{equation}\label{eq:weighted-coefficients}
 \begin{gathered}
 p_j=P(J_\tau=j),\qquad
 \mu_j=\E[S_\tau\ind_{\{J_\tau=j\}}],\\
 \mathcal W=\sum_j\frac{p_j}{\sigma_j},\qquad
 \mathcal U=\sum_j\frac{\mu_j}{\sigma_j}.
 \end{gathered}
\end{equation}
The moment budget implies $\sum_jp_j=1$. Lemma~\ref{lem:deadline} gives
\begin{equation}\label{eq:weighted-control}
 \frac1{\sigma_+}\le\mathcal W\le\frac1{\sigma_-},\qquad
 |\mu_j|\le2B_\star m_{\rm tr}p_j,\qquad
 |\mathcal U|\le2B_\star m_{\rm tr}\mathcal W
                 \le2B_\star K_n\mathcal W .
\end{equation}
Zero-probability labels contribute zero. In particular, summing the
label contributions does not introduce a factor equal to the number
of labels.

Throughout this section fix $C_\tau>0$ and suppress $n$ in $K_n$.
Constants are uniform over all controllers in
$\mathfrak F_n(K,C_\tau)$, including designs whose homogeneous kernels
depend on the prescribed $n$ and level. The absorption time is always
the actual time under the same controller continued past $n$.

\subsection{Stopped second and third moments from bounded stopping}

\begin{lemma}[Moment bounds with only the stated absorption budget]
\label{lem:moments}
Write $\xi_i=Z_{A_i}(Y_i)-D_*$ and
$H_\tau=\E_P\tau^{3/2}$. Then
\begin{align}
 \E S_\tau^2&\le B_\star^2 H_\tau^{2/3},\label{eq:stopped-second}\\
 \E|S_\tau|^3&\le27B_\star^3 H_\tau,\label{eq:stopped-third}\\
 \E(|S_\tau|\tau)&\le3B_\star H_\tau.\label{eq:mixed-moment}
\end{align}
If $p_n=P(\tau>n/2)$, then
\begin{equation}\label{eq:late-moments}
 p_n\le 2^{3/2}H_\tau n^{-3/2},\qquad
 \E[|S_\tau|\ind_{\{\tau>n/2\}}]\le6B_\star H_\tau/n.
\end{equation}
\end{lemma}
\begin{proof}
For a fixed integer $N$, let $T_N=\tau\wedge N$,
$d_i=\xi_i\ind_{\{i\le\tau\}}$, $\widetilde M_k=\sum_{i=1}^k d_i$ for $k\le N$,
and $\widetilde M_N^*=\max_{0\le k\le N}|\widetilde M_k|$.
With respect to the actual history, $\{i\le\tau\}$ is predictable and
$\E(\xi_i\mid\F_{i-1})=0$, since every used action belongs to $\M$.
These stopped variables are bounded. The martingale square identity
gives
\[
 \E \widetilde M_N^2=\sum_{i=1}^N\E d_i^2
          \le B_\star^2\E T_N .
\]
Fatou and $\E\tau\le H_\tau^{2/3}$ prove
\eqref{eq:stopped-second}.

For completeness, the cubic estimate also follows from bounded
arguments. Taylor's integral formula gives, for real $x,y$,
\[
 |x+y|^3\le |x|^3+3x|x|y+3|x|y^2+|y|^3.
\]
Conditional centering and summation yield
\begin{equation}\label{eq:cubic-start}
 \E|\widetilde M_N|^3
 \le3B_\star^2\E(\widetilde M_N^*T_N)+B_\star^3\E T_N .
\end{equation}
A bounded first-crossing argument for the submartingale $|\widetilde M_k|$ gives
\[
 \lambda P(\widetilde M_N^*\ge\lambda)
 \le \E[|\widetilde M_N|\ind_{\{\widetilde M_N^*\ge\lambda\}}].
\]
Integrating against $3\lambda\,d\lambda$ and applying H\"older gives
\[
 \E(\widetilde M_N^*)^3\le\frac32\E[|\widetilde M_N|(\widetilde M_N^*)^2],
 \qquad \|\widetilde M_N^*\|_3\le\frac32\|\widetilde M_N\|_3.
\]
Put $X_N=\|\widetilde M_N\|_3$ and $H_N=\E T_N^{3/2}$.
Because $T_N$ is integer-valued, $\E T_N\le H_N$.
Equation \eqref{eq:cubic-start} and H\"older imply
\[
 X_N^3\le\frac92 B_\star^2X_NH_N^{2/3}+B_\star^3H_N.
\]
If $H_N=0$ the assertion is immediate. Otherwise
$r=X_N/(B_\star H_N^{1/3})$ obeys $r^3\le(9/2)r+1$, which forces
$r<3$. Absorption is almost sure and $\widetilde M_N\to S_\tau$, so Fatou proves
\eqref{eq:stopped-third}. This proof derives its numerical constant
without assuming a higher moment of $\tau$ or using unbounded cubic
optional stopping.

H\"older now gives
\[
 \E(|S_\tau|\tau)
 \le(\E|S_\tau|^3)^{1/3}H_\tau^{2/3}
 \le3B_\star H_\tau.
\]
Markov's inequality proves the first bound in
\eqref{eq:late-moments}. A further application of H\"older gives
\[
 \E[|S_\tau|\ind_{\{\tau>n/2\}}]
 \le3B_\star H_\tau^{1/3}p_n^{2/3}
 \le6B_\star H_\tau/n .
\]
\end{proof}

\subsection{The full CDF, including every late history}

\begin{proposition}[A uniform expansion on the $K_n$ scale]
\label{prop:fast-CDF}
For every fixed finite $R>0$, uniformly over
$\mathsf C\in\mathfrak F_n(K_n,C_\tau)$ and $|x|\le RK_n$,
\begin{equation}\label{eq:fast-CDF}
 P_{\mathsf C}(L_n\le nD_*+x)
 =\frac12+\frac{\varphi(0)}{\sqrt n}
       (\mathcal W x-\mathcal U)
   +O_R\!\left(n^{-1/2}+K_n^3n^{-3/2}\right).
\end{equation}
The same expansion holds for the strict CDF.
\end{proposition}
\begin{proof}
Let $\mathcal H_n=\{\tau\le n/2\}$. On this event, condition on the
actual stopped history $\F_\tau$. The absorption-producing observation
is included in $S_\tau$; the suffix consists of exactly $n-\tau$
independent observations at the realized label's fixed action.
Thus the independent Berry--Esseen bound gives
\[
 P(L_n\le nD_*+x\mid\F_\tau)
 =\Phi\!\left(\frac{x-S_\tau}
                  {\sigma_{J_\tau}\sqrt{n-\tau}}\right)
   +O(n^{-1/2})
 \quad\hbox{on }\mathcal H_n,
\]
with a uniform constant since $n-\tau\ge n/2$ and
$\sigma_{J_\tau}\ge\sigma_->0$. Write the exact late contribution as
\[
 R_n(x)=P(L_n\le nD_*+x,\mathcal H_n^c),\qquad
 0\le R_n(x)\le p_n.
\]
The full CDF is the early conditional average plus $R_n(x)$, up to
the averaged $O(n^{-1/2})$ error. In particular, paths with $\tau>n$
are still present; no fictitious independent suffix is assigned to them.

For all real $z$,
\begin{equation}\label{eq:normal-cubic}
 |\Phi(z)-1/2-\varphi(0)z|\le\varphi(0)|z|^3/6.
\end{equation}
Indeed, integrate $0\le1-e^{-u^2/2}\le u^2/2$ and use symmetry.
This global bound does not require a pathwise small stopped score.
The early cubic remainder is at most
\[
 Cn^{-3/2}\bigl(|x|^3+\E|S_\tau|^3\bigr)
 =O_R(K^3n^{-3/2})
\]
by Lemma~\ref{lem:moments} and $H_\tau\le C_\tau K^3$.
On $0\le t\le n/2$,
\[
 |(n-t)^{-1/2}-n^{-1/2}|\le\sqrt2\,t n^{-3/2}.
\]
Replacing the early linear denominator therefore costs at most
\[
 Cn^{-3/2}\bigl(|x|\E\tau+\E(|S_\tau|\tau)\bigr)
 =O_R(K^3n^{-3/2}).
\]
The constant term obeys
\[
 \left|\frac12P(\mathcal H_n)+R_n(x)-\frac12\right|
 \le p_n/2=O(K^3n^{-3/2}).
\]
Finally restore the linear expectations from $\mathcal H_n$ to all
eventual labels. The absolute error is at most
\begin{align*}
 \frac{C}{\sqrt n}
 \left(|x|p_n+\E[|S_\tau|\ind_{\mathcal H_n^c}]\right)
 &=O_R(K^4n^{-2}+K^3n^{-3/2})\\
 &=O_R(K^3n^{-3/2}),
\end{align*}
since $K/\sqrt n\to0$. The restored linear term is precisely
$\varphi(0)(\mathcal W x-\mathcal U)/\sqrt n$.
These estimates prove \eqref{eq:fast-CDF}. Uniformity on a slightly
larger interval permits a left limit and proves the strict-CDF version.
\end{proof}

The error in \eqref{eq:fast-CDF}, relative to $K_n/\sqrt n$, is
\begin{equation}\label{eq:relative-error}
 O_R(K_n^{-1}+K_n^2/n)=o(1).
\end{equation}
Consequently the argument covers every diverging
$K_n=o(\sqrt n)$, with no additional restriction such as
$K_n=o(n^{1/3})$.

\begin{remark}[Atoms for a general fast-absorbing controller]
\label{rem:general-atoms}
Conditioning on the early suffix and retaining the late probability
gives only the general estimate
\[
 \sup_tP(L_n=t)\le Cn^{-1/2}+p_n
 =O(n^{-1/2}+K_n^3n^{-3/2}).
\]
Its second term can exceed $n^{-1/2}$. We do not use a uniform
$O(n^{-1/2})$ atom or unit-shell estimate for this whole class.
The stronger interval estimates for the two explicit constructions
were proved separately. The converse uses actual accepted probability
and remains valid for every size of cutoff tie.
\end{remark}

\section*{Declarations}
No external funding was received. The author declares no conflicts of interest. All inputs are specified in the text. No external datasets were used. The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.


\begin{thebibliography}{99}
\small
\raggedright
\bibitem{Cover}
T. M. Cover, ``Hypothesis testing with finite statistics,''
\emph{Annals of Mathematical Statistics} \textbf{40}(3), 828--835 (1969).
\url{https://isl.stanford.edu/~cover/papers/paper014.pdf}.

\bibitem{CH}
T. M. Cover and M. E. Hellman, ``The two-armed-bandit problem with
time-invariant finite memory,'' \emph{IEEE Transactions on Information
Theory} \textbf{16}(2), 185--195 (1970).
\url{https://www-ee.stanford.edu/~hellman/publications/03.pdf}.

\bibitem{Flower}
R. A. Flower and M. E. Hellman, \textquotedblleft Hypothesis testing with
finite memory in finite time,\textquotedblright{}
\emph{IEEE Transactions on Information Theory}
\textbf{18}(3), 429--431 (1972).
\url{https://ee.stanford.edu/~hellman/publications/10.pdf}.

\bibitem{Hayashi}
M. Hayashi, ``Discrimination of two channels by adaptive methods and its
application to quantum system,'' \emph{IEEE Transactions on Information
Theory} \textbf{55}(8), 3807--3820 (2009).
\href{https://doi.org/10.1109/TIT.2009.2023726}{doi:10.1109/TIT.2009.2023726}.
\url{https://arxiv.org/abs/0804.0686}.

\bibitem{SHW}
F. Salek, M. Hayashi, and A. Winter, ``Usefulness of adaptive strategies
in asymptotic quantum channel discrimination,'' \emph{Physical Review A}
\textbf{105}, 022419 (2022).
\href{https://doi.org/10.1103/PhysRevA.105.022419}{doi:10.1103/PhysRevA.105.022419}.
\url{https://arxiv.org/abs/2011.06569}.

\bibitem{NAV}
S. Nitinawarat, G. K. Atia, and V. V. Veeravalli, ``Controlled sensing for
multihypothesis testing,'' \emph{IEEE Transactions on Automatic Control}
\textbf{58}(10), 2451--2464 (2013).
\href{https://doi.org/10.1109/TAC.2013.2261188}{doi:10.1109/TAC.2013.2261188}.
\url{https://arxiv.org/abs/1205.0858}.

\bibitem{Berg}
T. Berg, O. Shayevitz, and O. Ordentlich, ``Binary hypothesis testing with
deterministic finite-memory decision rules,'' arXiv:2005.07445 (2020).
\url{https://arxiv.org/abs/2005.07445}.

\bibitem{BGZ}
M. Braverman, S. Garg, and O. Zamir, \textquotedblleft Tight space
complexity of the coin problem,\textquotedblright{}
\emph{Electronic Colloquium on Computational Complexity},
Report TR21-083 (2021).
\url{https://eccc.weizmann.ac.il/report/2021/083/}.

\bibitem{WSA}
A. B. Wagner, N. V. Shende, and Y. Altu\u{g}, ``A new method for
employing feedback to improve coding performance,'' \emph{IEEE
Transactions on Information Theory} (2020).
\url{https://arxiv.org/abs/1908.11428}.

\bibitem{PT}
J. Pitman and W. Tang, \textquotedblleft Tree formulas, mean first
passage times and Kemeny's constant of a Markov chain,\textquotedblright{}
\emph{Bernoulli} \textbf{24}(3), 1942--1972 (2018).
\url{https://arxiv.org/abs/1603.09017}.

\bibitem{CGS}
L. H. Y. Chen, L. Goldstein, and Q.-M. Shao, \emph{Normal Approximation
by Stein's Method}, Springer, Heidelberg (2011), Chapter 3,
Theorem 3.6.
\href{https://doi.org/10.1007/978-3-642-15007-4_3}{doi:10.1007/978-3-642-15007-4\_3}.

\bibitem{Esseen}
C.-G. Esseen, Fourier analysis of distribution functions. A mathematical study
of the Laplace--Gaussian law,
\emph{Acta Mathematica} \textbf{77}, 1--125 (1945).
\href{https://doi.org/10.1007/BF02392223}{doi:10.1007/BF02392223}.

\bibitem{Billingsley}
P. Billingsley, \emph{Convergence of Probability Measures}, 2nd ed.,
Wiley, New York (1999).
\href{https://doi.org/10.1002/9780470316962}{doi:10.1002/9780470316962}.
\end{thebibliography}
\end{document}